\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt,headsep=13pt,footskip=20pt]{geometry}
\usepackage{titlesec,fancyhdr,xcolor}
\definecolor{ink}{HTML}{154E61}
\usepackage[unicode,hypertexnames=false,bookmarksopen=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
 pdfauthor={Zhennuo Xiang},
 pdftitle={Geometric Rigidity and Operator Approximation in Mazur's Rotation Problem}}
\titleformat{\section}{\large\bfseries}{\thesection.}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{1.35em plus .2em}{.65em}
\titlespacing*{\subsection}{0pt}{.95em plus .1em}{.38em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal P}
\newcommand{\Lo}{\mathcal L}
\newcommand{\Hi}{\mathcal U}
\newcommand{\W}{\mathcal W}
\newcommand{\uf}{\mathfrak U}
\newcommand{\End}{\mathcal B}
\newtheoremstyle{result}{.75em}{.65em}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Geometric Rigidity and Operator Approximation\\[3pt] in Mazur's Rotation Problem\par}
\vspace{1.1em}
{\large Zhennuo Xiang\par}
\vspace{.25em}
{\small Central University of Finance and Economics\par}
{\small\href{mailto:zhennuoxiang@gmail.com}{\texttt{zhennuoxiang@gmail.com}}\par}
\end{center}

\begin{center}
\begin{minipage}{.94\linewidth}\small
\noindent\textbf{Abstract.}\quad
We give three criteria for the norm of a real Banach space to come from an inner product. For a separable transitive space, compactness of pairs of unit vectors modulo simultaneous isometries suffices. For an almost transitive space, a single step size $0<a<1$ suffices if, for every pair of unit vectors $x,y$, an isometry can send $x$ arbitrarily close to the normalization of $x+ay$ while moving $y$ by at most $1/2$ up to arbitrarily small error. Finally, fix a unit vector in a separable transitive space and let $M$ be the closed linear span of its stabilizer and the compact operators. Unless the norm is Hilbertian, a comeagre set of isometries has operator-norm distance one from $M$, and every nonmeagre set has nonseparable image in the quotient by $M$. The proofs use second derivatives of the squared norm and contact sets of optimal inner products.
\end{minipage}
\end{center}

\section{Introduction}\label{sec:intro}
Let $X$ be a nonzero real Banach space with norm $N$, unit sphere $S_X$ and group $G=\Iso(X)$ of surjective linear isometries. The norm is \emph{transitive} if $Gx=S_X$ for each $x\in S_X$, and \emph{almost transitive} if every such orbit is dense. We call $N$ \emph{Hilbertian} if $N^2$ is the diagonal of an inner product. All distances on $X$ refer to the given norm. We use $\|\cdot\|$ for the associated dual and operator norms.

Mazur's question, recorded by Banach in the remarks on Chapter XI, \S5 of \cite{Banach}, asks whether every transitive norm on a separable Banach space is Hilbertian. Cabello S\'anchez, Ferenczi and Randrianantoanina \cite[Problems 1.1 and 1.2]{CFR} distinguish the existence of an equivalent Hilbert norm from the identification of the given norm. Both steps occur below. The question left by our results is whether transitivity and separability alone imply any of the additional conditions in Theorems~\ref{th:A}--\ref{th:C}.

\subsection{Pairs and one prescribed step}
We say that \emph{pairs are compact modulo isometries} if for every sequence $(x_n,y_n)$ in $S_X^2$ there are indices $n_j$ increasing to infinity and $g_j\in G$ such that both $g_jx_{n_j}$ and $g_jy_{n_j}$ converge in norm. The same isometry acts on the two entries. Equivalently, the metric space of orbit closures for the diagonal action on $S_X^2$ is compact, with distance given by the infimum of the maximum of the two coordinate distances over simultaneous moves of one pair.

\begin{mainthm}\label{th:A}
Let $X$ be separable and $N$ transitive. Then $N$ is Hilbertian if and only if pairs are compact modulo isometries.
\end{mainthm}

For an almost transitive norm, set $\widehat w=w/N(w)$ for $w\ne0$. Given $0<a<1$, put
\begin{equation}\label{eq:step}
\begin{split}
 b_a(x,y)&=\lim_{\eps\downarrow0}\inf\{N(gy-y):g\in G,\ N(gx-\widehat{x+ay})<\eps\},\\
 B(a)&=\sup_{x,y\in S_X} b_a(x,y).
\end{split}
\end{equation}
The limit is monotone and belongs to $[0,2]$. Thus $B(a)\le b$ allows the two errors to be bounded by $\eps$ and $b+\eps$ for every $\eps>0$, with a new isometry allowed at each accuracy.

\begin{mainthm}\label{th:B}
Let $N$ be almost transitive. If $\inf_{0<a<1}B(a)\le 1/2$, then $N$ is Hilbertian. In particular, $B(a)\le 1/2$ at a single step suffices. For a Hilbert norm the infimum is zero.
\end{mainthm}

In fact, for the Hilbertian conclusion it is enough to control a single scalar for each test direction. For $x,z,y\in S_X$ and $f\in S_{X^*}$ with $f(y)=1$, define
\begin{equation}\label{eq:gamma}
 \gamma(x,z;y,f)=\lim_{\eps\downarrow0}\sup\{|f(gy)|:g\in G,\ N(gx-z)<\eps\}.
\end{equation}
Theorem~\ref{th:scalar} shows that a uniform positive lower bound for $\gamma$ when $N(x-z)$ is small characterizes Hilbert norms among almost transitive norms. The absolute value permits a change of sign. The quantifiers allow the isometry to depend on $y$ and $f$.

\subsection{Approximation by the stabilizer}
For $e\in S_X$ write $K_e=\{g\in G:ge=e\}$. In the space $\End(X)$ of bounded operators let
\begin{equation}\label{eq:algebra}
 \M_e=\overline{\Span_{\R} K_e+\K(X)}^{\,\|\cdot\|},
 \qquad Q_e:\End(X)\longrightarrow \End(X)/\M_e ,
\end{equation}
where $\K(X)$ denotes the compact operators and $Q_e$ is the Banach space quotient map. The subspace $\M_e$ is a unital algebra since $K_e$ is a group and $\K(X)$ is an ideal. We use no multiplication on the quotient. On $G$ we use the strong operator topology. A set is \emph{meagre} if it is a countable union of nowhere dense sets and \emph{comeagre} if its complement is meagre.

\begin{mainthm}\label{th:C}
Suppose $X$ is separable and $N$ is transitive. Fix $e\in S_X$. The following assertions are equivalent.
\begin{enumerate}
\item[$\mathrm{(i)}$] $N$ is Hilbertian.
\item[$\mathrm{(ii)}$] $Q_e(G)=\{0\}$.
\item[$\mathrm{(iii)}$] $\{g\in G:\|Q_e(g)\|<1\}$ is nonmeagre.
\item[$\mathrm{(iv)}$] $Q_e(E)$ is norm separable for some nonmeagre $E\subset G$.
\end{enumerate}
If $\mathrm{(i)}$ fails, then $\dist(g,\M_e)=1$ for a comeagre set of $g\in G$. Moreover, there is $\alpha>0$ such that every nonempty open subset of $G$ contains a Cantor set whose distinct members have images at distance at least $\alpha$ in the quotient.
\end{mainthm}

For a Hilbert norm a single reflection taking $ge$ to $e$ gives $g=k+C$ with $k\in K_e$ and $\operatorname{rank}C\le1$. In the other branch zero already realizes the best approximation for a typical $g$. Hahn--Banach then gives a norm-one functional on $\End(X)$ vanishing on $\M_e$ and taking value one at $g$. This conclusion concerns one fixed $e$ at a time.

The implications from $\mathrm{(iii)}$ and $\mathrm{(iv)}$ require different arguments. A separable subset of a normed space can lie entirely on the unit sphere. To pass from a bound at the origin to a bound at every centre, we recover a rotation from three operator differences in Lemma~\ref{lem:recovery}.

\subsection{Related results and the argument}
Effros's open mapping theorem \cite{Effros} supplies local rotations in the strong operator topology for a transitive action on a separable sphere. A stronger condition, microtransitivity in the operator norm, requires an isometry close to the identity on the whole unit ball. Under the quantitative Lipschitz-transitivity assumption, Cabello S\'anchez \cite[Theorem 2.4]{Wheel} proves analyticity of the norm away from zero. Hughes \cite[Theorem 1]{Hughes} proves that microtransitivity alone implies the Hilbertian conclusion, over both the real and complex fields. Hamad \cite{Hamad} obtains an isomorphic Hilbert space when a contraction sending one nearby point to the other can always be chosen at operator-norm distance at most a fixed constant less than one from the identity. In Theorem~\ref{th:B} the maps are surjective isometries, the target may be approached, and only the displacement of the prescribed second vector is tested. For real spaces the theorem in particular gives another proof of the microtransitive implication.

Ibarluc\'ia and Megrelishvili \cite[Theorem 5.9]{IM} prove uniform microtransitivity for transitive isometric actions of Roelcke precompact Polish groups on Polish metric spaces. Their group carries its given topology. Theorem~\ref{th:A} uses compactness only for pairs, followed by a uniform estimate on one moving direction. In another direction, \cite[Theorem 2.31]{CFR} assumes almost transitivity of a point stabilizer on the sphere of a supporting hyperplane. Theorem~\ref{th:C} uses the closed linear span of the stabilizer in operator norm after allowing compact errors.

There is also a sequence of results on perturbations of the identity. Tanaka \cite{Tanaka} treats convex-transitive norms admitting a nonidentity isometry that differs from the identity by a finite-rank operator. Earlier work of the author treats Kalton's property (M), stability and certain operator subspaces \cite{XiangM,XiangS,XiangO}. Borzdy\'nski \cite{Bor} studies contractive projections of finite codimension, in particular on reflexive almost transitive spaces. For infinite-dimensional almost transitive spaces with a non-Hilbertian norm, Tcaciuc \cite[Theorems 1.1 and 1.2]{Tca} obtains $\|I-C\|\ge 1+c_X\|C\|$ for every compact $C$, with $c_X>0$. In Theorem~\ref{th:C} the approximant also contains an arbitrary real linear combination of elements of $K_e$. This term can have infinite rank. The conclusion concerns generic rotations under the separable transitive hypothesis.

The common geometric step starts with the inner and outer contacts of a distance ellipsoid. Ader's three-dimensional criterion \cite{Ader} and its formulation in terms of two finite decompositions by Grundbacher and Kobos \cite[Theorem 1.2]{GK} provide the finite-dimensional context. Section~\ref{sec:optimal} gives the tensor formula we need by separation. In Section~\ref{sec:rigid} we test the two decompositions against a varying Hessian. They yield a triangle at the upper extremum and a pair at the lower extremum in an ultrapower. An inclusion between contact sets along two successive edges becomes equality by following closed subspaces around a plane. This forces the upper extremum to be one.

Two inputs make this argument work. We need a uniform second-order expansion and a way to rule out strict inclusions of nearby equivariant subspaces. Section~\ref{sec:rigid} obtains the expansion by correcting the derivative of one real-valued function at a time, using an elementary substitute for Preiss's theorem \cite{Preiss} and a variational argument. Section~\ref{sec:steps} supplies both inputs from \eqref{eq:gamma}. For the signed bound furnished by Theorem~\ref{th:B}'s hypothesis, a quadratic penalty gives a direct estimate on the second differences of the duality map. It yields a uniform error bound at dyadic scales. Section~\ref{sec:operators} obtains them from approximation by the stabilizer, using a local cancellation of compact errors. Section~\ref{sec:quotient} proves the assertion about the quotient norm.

\section{Extremal geometry of optimal inner products}\label{sec:optimal}
\subsection{Quadratic estimates}
In the next two sections $E$ denotes a real Banach space, again with norm $N$. The acting group $\Gamma$ may be a subgroup of $\Iso(E)$. We write
\begin{equation}\label{eq:dif}
 F(x)=\tfrac12 N(x)^2,\quad
 D_t(x,v)=F(x+tv)+F(x-tv)-2F(x),\quad
 M(t)=\sup_{x,v\in S_E}D_t(x,v).
\end{equation}
For $t>0$, $t^2\le M(t)\le 2t+t^2$. The lower bound uses $v=x$. The function $D_t(x,\cdot)$ is nonnegative, convex and even, so $D_t(x,v)$ increases with $|t|$ in the weak sense. By homogeneity, $M(t)\le Ct^2$ for all $t>0$ is equivalent to
\begin{equation}\label{eq:quad}
 F(x+h)+F(x-h)-2F(x)\le C N(h)^2\qquad (x,h\in E).
\end{equation}
We call \eqref{eq:quad} a quadratic upper bound. Only small positive $t$ need be tested since $M(t)/t^2\le 1+2/t$.

\begin{lem}\label{lem:quad}
Under \eqref{eq:quad}, $F$ has a $C$-Lipschitz Fr\'echet derivative $J$, and
\begin{equation}\label{eq:first}
 0\le F(x+h)-F(x)-J(x)h\le \tfrac C2 N(h)^2 .
\end{equation}
If $E^*$ also satisfies a quadratic upper bound with constant $C_*$, the left side in \eqref{eq:first} can be replaced by $N(h)^2/(2C_*)$. In this case $E$ admits an equivalent Hilbert norm.
\end{lem}
\begin{proof}
For fixed $x,h$, the continuous function $s\mapsto F(x+sh)-Cs^2N(h)^2/2$ is midpoint concave, hence concave. Convexity of $F$ gives the opposite ordering of the one-sided slopes at zero, so they agree. A supporting functional of $F$ at $x$ exists by Hahn--Banach and gives this derivative on each line. The two tangent inequalities give \eqref{eq:first}, hence Fr\'echet differentiability.

Apply the upper bound to $F-J(y)$ at $x$. This function takes its minimum at $y$. For $s>0$ subtract $sv$ from $x$, where $N(v)=1$, and take the supremum of $(J(x)-J(y))v$. Optimizing in $s$ gives
\[
 \frac{\|J(x)-J(y)\|^2}{2C}
 \le F(x)-F(y)-J(y)(x-y)\le \frac C2 N(x-y)^2 .
\]
In particular $E$ is uniformly smooth and hence reflexive. Indeed, averaging the squared norms of $x\pm h$ for $N(x)=1$ bounds the mean of their norms by $\sqrt{1+CN(h)^2}$. The normalized duality map $J$ satisfies $\|J(x)\|=N(x)$, $J(x)x=N(x)^2$, and $J(gx)=(g^{-1})^*J(x)$. Reflexivity gives $J(S_E)=S_{E^*}$.

Suppose the dual bound holds. Put $F_*(f)=\|f\|^2/2$. The derivative of $F_*$ at $J(x)$ is evaluation at $x$, by equality in $f(x)\le F(x)+F_*(f)$. Apply this inequality at $x+h$ with $f=J(x)+\ell$ and use the dual upper bound. The remainder in \eqref{eq:first} is at least $\ell(h)-C_*\|\ell\|^2/2$. Taking the supremum over $\ell$ gives the asserted lower bound.

On any finite-dimensional subspace convolve the restriction of $F$ with a smooth compactly supported probability density. Its central differences retain both quadratic bounds. The Hessian at zero of the convolution therefore gives a symmetric form $A$ with $N(h)^2/C_*\le A(h,h)\le CN(h)^2$. These bounds extend to a single form on $E$ by compactness. In the product of intervals $[-CN(u)N(v),CN(u)N(v)]$ indexed by $(u,v)\in E^2$, the symmetry, bilinearity and diagonal bounds are closed constraints. Every finite list is realized on the span of the vectors involved, with the mixed bounds following from Cauchy--Schwarz. This proves the assertion.
\end{proof}

\subsection{Two decompositions of the same tensor}
Suppose for now that $E$ admits an equivalent Hilbert norm. For a continuous symmetric bilinear form $A$ write $A[v]=A(v,v)$ and $Av=A(v,\cdot)$. Inequalities between forms are diagonal inequalities. Set
\begin{equation}\label{eq:D}
 D=D(E)=\inf\{d:\text{some }A\text{ satisfies }N^2\le A\le dN^2\},\qquad
 \B=\{A:N^2\le A\le DN^2\}.
\end{equation}
Thus $D$ is the square of the least distortion into a Hilbert space. The product compactness argument of Lemma~\ref{lem:quad}, with upper bound $D+1$, shows that $\B$ is nonempty and compact for pointwise convergence on pairs. It also shows that $D(E)$ is the supremum of $D(L)$ over nonzero finite-dimensional subspaces $L$ of $E$. Each $A\in\B$ has infimum $1$ and supremum $D$ on $S_E$, since otherwise a rescaling would lower the distortion.

For $x\in S_E$ define the two contact sets
\[
 \Lo_x=\{A\in\B:A[x]=1\},\qquad \Hi_x=\{A\in\B:A[x]=D\}.
\]
If $\Gamma$ acts almost transitively, both sets are nonempty. For instance, take $A\in\B$ and $g_n\in\Gamma$ with $A[g_nx]\to1$. A cluster point of the forms $(u,v)\mapsto A(g_nu,g_nv)$ belongs to $\Lo_x$. The upper contact is obtained in the same way. In particular $N^2\le A$ with equality at $x$ gives \eqref{eq:quad} with $C=D$ by taking central differences and scaling. For $A\in\Lo_x$ and $B\in\Hi_x$ differentiation at the contact gives
\begin{equation}\label{eq:contacts1}
 Ax=J(x),\qquad Bx=D J(x).
\end{equation}

The following elementary version of the distance-ellipsoid formula is convenient because the vectors need not be contact points in $E$. It also relates the argument to the Hilbert space criteria of Kwapie\'n \cite{Kwapien}. We give a direct proof to fix the normalization of the two measures below.

\begin{lem}\label{lem:tensor}
One has
\begin{equation}\label{eq:tensor}
 D=\sup\left\{
 \frac{\sum_i N(u_i)^2}{\sum_j N(v_j)^2}:
 \sum_i u_i\otimes u_i=\sum_j v_j\otimes v_j\ne0
 \right\},
\end{equation}
with finite families in $E$. The tensor identity can be tested against all symmetric bilinear forms on their finite-dimensional span.
\end{lem}
\begin{proof}
Testing against an optimal $A$ gives the upper bound. The ratio one is possible. Take $1<r<D$ and a finite-dimensional $L$ with $D(L)>r$. There are finitely many unit vectors $w_1,\dots,w_m$ in $L$ such that the subspace of vectors $(A[w_i])_{i=1}^m$, with $A$ ranging over symmetric forms on $L$, misses the box $[1,r]^m$. Indeed, impose first the bounds on the normalized vectors of a basis and on their normalized pairwise sums. These bounds confine all matrix entries to a compact box by polarization. If every finite test succeeded, compactness would give $D(L)\le r$.

Strict separation from the compact box gives coefficients $c_i$ annihilating the subspace and satisfying $\inf_{s\in[1,r]^m}\sum_i c_i s_i>0$. Thus
\[
 \sum_i c_i w_i\otimes w_i=0,\qquad
 \sum_{c_i>0} c_i>r\sum_{c_i<0}|c_i|.
\]
Both signs occur, as is seen by testing with any positive definite form. Splitting by sign and absorbing $\sqrt{|c_i|}$ into $w_i$ gives a ratio greater than $r$. Let $r$ increase to $D$.
\end{proof}

\subsection{Ultrapowers and duality}\label{sub:ultra}
Fix a free ultrafilter $\uf$ on $\N$. We use the standard Banach ultrapower construction \cite{Heinrich}. In $Y=E^{\uf}$ a vector $[x_n]$ is represented by a bounded sequence, two sequences being identified when $\lim_{\uf}N(x_n-y_n)=0$. Its norm is $\lim_{\uf}N(x_n)$. Indeed this is the quotient norm from $\ell_\infty(E)$, since one can discard the terms outside a set in $\uf$ on which the norms are at most the limit plus any prescribed positive error. The null sequences for this seminorm form a closed subspace. Thus $Y$ is complete. Constant sequences embed $E$ isometrically and each unit vector has a representative in $S_E$ at every index.

A uniformly bounded sequence of operators acts coordinatewise. We denote the group of all isometries $[g_n]$ with $g_n\in\Gamma$ by $\Gamma^{\uf}$. If $\Gamma$ acts almost transitively, then $\Gamma^{\uf}$ acts transitively, by choosing errors below $1/n$. When $D(E)$ is finite, an optimal form gives a form on $Y$ by taking ultralimits. Restriction to constant sequences proves the reverse inequality, so
\begin{equation}\label{eq:ultraD}
 D(Y)=D(E).
\end{equation}
The contact sets on $Y$ will always be formed using \emph{all} optimal forms on $Y$.

\begin{lem}\label{lem:dual}
Suppose $\Gamma$ acts almost transitively and \eqref{eq:quad} holds. Both $E$ and $Y$ are uniformly convex and uniformly smooth. In either space $J$ is a uniform homeomorphism of the sphere onto the dual sphere. On $Y$ one has
\[
 J([x_n])([v_n])=\lim_{\uf}J(x_n)v_n.
\]
Every functional on $Y$ is represented by a bounded sequence of functionals on $E$.
\end{lem}
\begin{proof}
The same quadratic bound passes to $Y$, and \eqref{eq:first} proves the displayed formula with its uniform remainder. Uniform smoothness implies reflexivity in both spaces. On $Y$ the weakly compact unit ball has an extreme point by Krein--Milman. By transitivity all sphere points are extreme. Failure of uniform convexity on $E$ would give unit sequences a fixed positive distance apart with midpoints tending to norm one. Their classes in $Y$ contradict this extremality. Uniform convexity passes from $E$ to $Y$ by applying the modulus to unit representatives, with the separation decreased by a factor of two.

The map $J$ is Lipschitz and onto the dual sphere there by Lemma~\ref{lem:quad}. Uniqueness of norming vectors follows from strict convexity. If $J(x)$ and $J(y)$ are close for unit $x,y$, evaluating $J(x)$ at $(x+y)/2$ shows that its norm is close to one, uniformly. Uniform convexity gives uniform continuity of the inverse. Finally each nonzero $\ell\in Y^*$ is $\|\ell\|J([w_n])$ for unit $w_n$, proving the last assertion.
\end{proof}

\section{Rigidity via contact sets}\label{sec:rigid}
Until Section~\ref{sub:triangle} $D(E)<\infty$ and $\Gamma$ acts transitively on $S_E$. Put $Y=E^{\uf}$ and $\Lambda=\Gamma^{\uf}$. We isolate two conditions for use in different settings.
\begin{description}
\item[$\mathrm{(R)}$] There are $\rho,c>0$ such that for each $p\in S_E$ and $f\in S_{E^*}$ there is a $v\in S_E$ with the following property. For every $q\in S_E$ satisfying $N(q-p)<\rho$ there exists $g\in\Gamma$ with
\begin{equation}\label{eq:R}
                       gq=p,\qquad |f(gv)|\ge c .
\end{equation}
\item[$\mathrm{(N)}$] There exists $\sigma>0$ such that every family of closed linear subspaces $V_p\subseteq Y$ indexed by $p\in S_Y$ with $V_{gp}=gV_p$ for all $g\in\Lambda$ satisfies
\begin{equation}\label{eq:N}
            N(p-q)<\sigma,\quad V_p\subseteq V_q
                      \quad\Longrightarrow\quad V_p=V_q .
\end{equation}
\end{description}
In (R) the test vector is chosen before the source $q$. In (N) one may check the implication on a single nonempty open ball in $S_Y$. Indeed, move the first point to its centre by transitivity. The same observation applies to (R) at a single target, conjugating the moves and transporting the functional.

\begin{thm}\label{th:rigid}
If $\mathrm{(R)}$ and $\mathrm{(N)}$ hold, then $D(E)=1$.
\end{thm}
The proof has two parts. We first show that (R) gives a uniform second derivative. We then use (N) to compare contact sets through these derivatives.

\subsection{Scalar derivatives}
By the contact argument in Section~\ref{sec:optimal}, \eqref{eq:quad} holds with $C=D(E)$. For $v\in E$ and $p\ne0$ put
\[
 \phi_v(x)=J(x)v,\qquad
 W_p=\{v:\phi_v\text{ is Fr\'echet differentiable at }p\}.
\]

\begin{lem}\label{lem:scalar}
Condition $\mathrm{(R)}$ implies $W_p=E$ for all $p\ne0$, and the analogous assertion holds on $Y$. On $E$ alone the same conclusion holds if, in place of $\mathrm{(R)}$, each orbit map $g\mapsto gp$ is open for the strong operator topology.
\end{lem}
\begin{proof}
Preiss's theorem \cite{Preiss} gives a dense set of Fr\'echet differentiability points for each $\phi_v$. One could use this directly by separating a proper $W_p$ from a point. Indeed $W_p$ is a closed subspace since convergence of test vectors gives convergence of the scalar functions in Lipschitz seminorm. We give an elementary argument adapted to \eqref{eq:quad}. Its main point is that the point of approximation is allowed to depend on the accuracy.

\emph{Approximation on one ball.} Let $\phi$ be real-valued and Lipschitz, let $U$ be an open ball and fix $\eps>0$. There are $q\in U$ and $\ell\in E^*$ such that for all sufficiently small $h$,
\begin{equation}\label{eq:affine}
            |\phi(q+h)-\phi(q)-\ell(h)|\le\eps N(h).
\end{equation}
Let $L$ be the Lipschitz constant of $\phi$ on $U$. If $L\le\eps$, take $\ell=0$. Otherwise choose $K\ge1$ and $0<\eta<L$ with $2\eta K+LC/K\le\eps$. A segment in $U$ has oriented slope greater than $L-\eta$. The restriction of $\phi$ to that segment, parametrized by arclength, is absolutely continuous. Its derivative exceeds $L-\eta$ at some interior point $q$, since the integral of the derivative is the increment. For the corresponding unit direction $u$ and all small $k>0$,
\[
 \phi(q+ku)-\phi(q),\quad\phi(q)-\phi(q-ku)\ \ge\ (L-2\eta)k .
\]
For $h\ne0$ take $k=K N(h)$. By \eqref{eq:first} and $2kN(w)\le k^2+N(w)^2$,
\[
             N(ku\pm h)\le k\pm J(u)h+C N(h)^2/k.
\]
Compare $\phi(q+h)$ with $\phi(q-ku)$ from above and with $\phi(q+ku)$ from below. The error in \eqref{eq:affine} with $\ell=LJ(u)$ is at most $2\eta k+LCN(h)^2/k$.

\emph{Moving the approximation to a given point.} Fix $p\in S_E$. Let $U_\eps$ consist of the vectors $v$ for which \eqref{eq:affine} holds for $\phi_v$ at $p$ with some $\ell$ and some error constant strictly less than $\eps$. This set is symmetric and convex and contains zero. It is open since $\operatorname{Lip}(\phi_v-\phi_w)\le C N(v-w)$. If $y\notin U_\eps$, separation gives $f\in S_{E^*}$ with $|f(v)|<f(y)$ for every $v\in U_\eps$.

Choose $v$ by (R) for $p,f$ and then $M>0$ with $Mc>f(y)$. Apply the first step to $\phi_{Mv}$ with accuracy $\eps/2$ in a ball about $p$ so small that $N(\widehat q-p)<\rho$ throughout. Positive homogeneity moves the estimate from $q$ to $\widehat q$ without changing its constant. For $g$ in \eqref{eq:R} with $g\widehat q=p$, equivariance gives $Mgv\in U_\eps$, a contradiction. Under the open orbit hypothesis, choose $v$ with $f(v)>f(y)$. Openness at the identity and inversion give, for every $z$ close to $p$ in the sphere, a $g$ with $gz=p$ and $f(gv)>f(y)$. Apply the same argument to $\phi_v$.

Thus $U_\eps=E$ for all $\eps>0$. For fixed $v$, any two approximating functionals differ in norm by at most the sum of their error constants, by testing sufficiently small multiples of each unit vector. Their limit as the error tends to zero is the Fr\'echet derivative. Homogeneity gives the result off the sphere.

To pass (R) to $Y$, write $p=[p_n]$ and $f=J([w_n])$ with unit representatives by Lemma~\ref{lem:dual}. For $p_n,J(w_n)$ select $v_n$ first. For any $q=[q_n]$ in the required ball, \eqref{eq:R} applies on a set in $\uf$. Taking the resulting $[g_n]$, with arbitrary isometries on the remaining indices, proves (R) on $Y$. The preceding argument then applies there.
\end{proof}

Whenever $W_p$ is the whole space at every nonzero point, define
\[
 H_p(h,v)=D\phi_v(p)h .
\]
This is a bilinear form of norm at most $C$. We have
\begin{equation}\label{eq:cov}
 H_{gp}(gh,gv)=H_p(h,v),\qquad H_{sp}=H_p\quad(s>0).
\end{equation}
For $p\in S_E$, $A\in\Lo_p$ and $B\in\Hi_p$, restricting $B/D\le N^2\le A$ to the line $p+th$ and differentiating twice at the contact gives
\begin{equation}\label{eq:sandwich}
 \frac1D N(h)^2\le B[h]/D\le H_p[h]\le A[h]\le D N(h)^2 .
\end{equation}
Indeed, the derivative of $F(p+th)$ in $t$ is $\phi_h(p+th)$, differentiable at zero. In particular the symmetric part of $H_p$ is an equivalent inner product invariant under the stabilizer of $p$. At this stage the argument uses only scalar derivatives.

\subsection{Passing the derivative through an ultrapower}
We record the elementary variational fact used below, a form of Ekeland's principle \cite{Ekeland}. For a continuous function $\psi$ bounded above on a complete metric space $(Z,d)$, a point $z_0$ and $\lambda>0$, there exists $z$ with
\begin{equation}\label{eq:var}
 \psi(z)\ge\psi(z_0)+\lambda d(z,z_0),\qquad
 \psi(w)\le\psi(z)+\lambda d(w,z)\quad(w\in Z).
\end{equation}
Indeed, put $P(b)=\{w:\psi(w)\ge\psi(b)+\lambda d(w,b)\}$. Choose $z_{j+1}\in P(z_j)$ within $2^{-j}$ of the supremum of $\psi$ on $P(z_j)$ in function value. These closed sets are nested and the step lengths have finite sum by telescoping. The limit $z$ lies in every $P(z_j)$. Any violation of the second inequality would belong to every $P(z_j)$ with value greater than $\psi(z)$, which contradicts the choice of $z_{j+1}$.

\begin{prop}\label{prop:transfer}
Assume $\mathrm{(R)}$. For every unit representative $p=[p_n]\in S_Y$ and bounded representatives $h=[h_n]$, $v=[v_n]$,
\begin{equation}\label{eq:exchange}
 H_p(h,v)=\lim_{\uf} H_{p_n}(h_n,v_n).
\end{equation}
The map $p\mapsto H_p$ on $S_E$ is uniformly continuous in bilinear form norm. The function $F$ is twice continuously Fr\'echet differentiable off zero and
\begin{equation}\label{eq:taylor}
 F(x+ty)+F(x-ty)=1+t^2H_x[y]+o(t^2)
\end{equation}
uniformly for $x,y\in S_E$.
\end{prop}
\begin{proof}
Both sides of \eqref{eq:exchange} exist by Lemma~\ref{lem:scalar}. For the fixed representative $(p_n)$ the right side is a bounded bilinear form $A$ on $Y$, since $\|H_{p_n}\|\le C$. Suppose $f=(A-H_p)(u,\cdot)\ne0$ for some $u\in Y$. By Lemma~\ref{lem:dual} write $f/\|f\|=[f_n]$ with unit $f_n$. Use (R) for $p_n,f_n$ to choose $v_n\in S_E$ and put $v=[v_n]$. Also represent $\ell=H_p(\cdot,v)$ by a bounded sequence $(\ell_n)$ in $E^*$.

\emph{Correction in one direction.} We claim that there are $q_n\in S_E$ such that
\begin{equation}\label{eq:correct}
 [q_n]=p,\qquad
 \lim_{\uf}\|H_{q_n}(\cdot,v_n)-\ell_n\|=0 .
\end{equation}
Choose $\delta_j\downarrow0$, with $0<\delta_j<1/4$, so that for $N(b)\le\delta_j$ in $Y$,
\[
       |\phi_v(p+b)-\phi_v(p)-\ell(b)|\le \delta_j/j .
\]
For $\psi_n(b)=\phi_{v_n}(p_n+b)-\phi_{v_n}(p_n)-\ell_n(b)$, it follows that
\[
       \sup_{N(b)\le\delta_j}|\psi_n(b)|\le 2\delta_j/j
\]
on a set $U_j\in\uf$. Otherwise choose a violating $b_n$ on the complement, zero elsewhere, and apply the preceding inequality to $[b_n]$, using Lemma~\ref{lem:dual}. Replace $U_j$ by $\{n\ge j\}\cap\bigcap_{i\le j}U_i$. On $U_1$ take $j=j(n)$ maximal with $n\in U_j$. Then $\lim_{\uf} j(n)=\infty$.

Apply \eqref{eq:var} to $\psi_n$ on the closed ball of radius $\delta_j$ about zero, starting at zero with $\lambda=4/j$. The first inequality gives $4N(b_n)/j\le\psi_n(b_n)\le 2\delta_j/j$, so $b_n$ is interior. The second inequality, applied in opposite directions, gives
\[
           \|H_{p_n+b_n}(\cdot,v_n)-\ell_n\|\le 4/j .
\]
Set $q_n=\widehat{p_n+b_n}$ on $U_1$ and $q_n=p_n$ elsewhere. Normalization changes $p_n+b_n$ by at most $\delta_j$ and preserves the derivative by \eqref{eq:cov}. This proves \eqref{eq:correct}.

\emph{Identification.} On a set in $\uf$, $N(q_n-p_n)<\rho$. The prior choice of $v_n$ now provides $g_nq_n=p_n$ and $|f_n(g_nv_n)|\ge c$. Take $g_n=I$ elsewhere. Then $g=[g_n]$ fixes $p$, and for every $h=[h_n]$ we have
\[
 \begin{aligned}
 A(gh,gv)&=\lim_{\uf} H_{q_n}(h_n,v_n)=\ell(h)\\
         &=H_p(h,v)=H_p(gh,gv).
 \end{aligned}
\]
Taking $h=g^{-1}u$ gives $f(gv)=0$, whereas $|f(gv)|\ge c\|f\|$. This proves \eqref{eq:exchange} for every choice of $(p_n)$.

\emph{Uniformity.} If uniform continuity on $S_E$ fails, choose $p_n,q_n\in S_E$ with $N(p_n-q_n)\to0$ and unit $h_n,v_n$ with $(H_{p_n}-H_{q_n})(h_n,v_n)$ bounded below by a positive constant, reversing $h_n$ if necessary. Formula \eqref{eq:exchange} at $[p_n]=[q_n]$ contradicts this. On any segment avoiding zero we may now integrate the continuous scalar derivative,
\[
 (J(x+h)-J(x))v=\int_0^1 H_{x+sh}(h,v)\,ds .
\]
For $N(x)=1$, $N(h)<1/2$, the normalized points on the segment are within $2N(h)$ of $x$. Using \eqref{eq:cov} and taking the supremum over $N(v)=1$ gives $J(x+h)=J(x)+H_x(h,\cdot)+o(N(h))$ uniformly. Thus $H$ is the continuous second Fr\'echet derivative off zero, in particular symmetric. Integrating once more gives \eqref{eq:taylor}.
\end{proof}

\subsection{A common scale for all directions}\label{sub:triangle}
For the rest of this section it suffices that $\Gamma$ act almost transitively on $S_E$, with $D=D(E)<\infty$ as before. On $Y=E^{\uf}$ consider the family
\begin{equation}\label{eq:contactfield}
 V_p=\bigcap_{A,A'\in\Lo_p}\ker(A-A')\qquad (p\in S_Y).
\end{equation}
Here the forms act from $Y$ to $Y^*$. Each $V_p$ is closed, contains $p$ by \eqref{eq:contacts1}, and satisfies $V_{gp}=gV_p$ because pullback by $g$ bijects $\Lo_{gp}$ with $\Lo_p$.

\begin{thm}\label{th:common}
Assume \eqref{eq:N} holds for the family \eqref{eq:contactfield} with some $\sigma>0$. Suppose there are continuous bilinear forms $H_x$ on $E$, indexed by $x\in S_E$, such that for every $\eps>0$ there is a single $0<t\le1$ with
\begin{equation}\label{eq:scale}
 |F(x+ty)+F(x-ty)-1-t^2H_x[y]|\le\eps t^2
                     \qquad (x,y\in S_E).
\end{equation}
Then $D=1$.
\end{thm}

Neither continuity in the base point nor a prescribed rate for the scale is required. To see the connection with Theorem~\ref{th:rigid}, observe that Proposition~\ref{prop:transfer} gives \eqref{eq:scale}, and (N) applies to \eqref{eq:contactfield}.

Write $S_t(x,y)=F(x+ty)+F(x-ty)$. For unit $x,y$, $A\in\Lo_x$ and $B\in\Hi_x$,
\[
 1+t^2B[y]/D\le S_t(x,y)\le 1+t^2A[y].
\]
Comparing with \eqref{eq:scale} and letting $\eps\downarrow0$ proves \eqref{eq:sandwich} for these forms. For unit representatives $x=[x_n],y=[y_n]$ in $Y$ put
\begin{equation}\label{eq:diagtransfer}
                   H_x[y]=\lim_{\uf}H_{x_n}[y_n].
\end{equation}
This limit exists by boundedness. At each scale in \eqref{eq:scale} it lies within $\eps$ of $(S_t(x,y)-1)/t^2$. Two choices of representatives therefore give values at distance at most $2\eps$ for every $\eps>0$. The same observation gives invariance under simultaneous isometries on $Y$. The comparison with $S_t$ proves \eqref{eq:sandwich} on $Y$ for \emph{all} optimal forms, whether or not represented by sequences. Only the diagonal values in \eqref{eq:diagtransfer} will be used. The full derivative identity \eqref{eq:exchange} served earlier to establish uniformity. 

\subsection{Extremal configurations}
Assume \eqref{eq:scale} and $D>1$. In $Y$ call $x,y\in S_Y$ an \emph{upper pair} if $H_x[y]=H_y[x]=D$, and a \emph{lower pair} if both values equal $1/D$.

\begin{lem}\label{lem:triangle}
There are three unit vectors in $Y$ forming upper pairs on all three edges. Every unit vector in $Y$ belongs to a lower pair.
\end{lem}
\begin{proof}
Given $\eps>0$, choose $t$ by \eqref{eq:scale}, then choose a decomposition in \eqref{eq:tensor} with ratio $1\le r\le D$ and $D-r\le t^2\eps$. Drop zero terms, normalize each vector and give it weight proportional to its original squared norm on its own side. The two finitely supported probabilities $\mu,\nu$ on $S_E$ then satisfy
\begin{equation}\label{eq:measure}
            r\,\E_{\mu} u\otimes u=\E_{\nu} v\otimes v .
\end{equation}
For $A\in\B$, testing this equality with $A$ gives
\begin{equation}\label{eq:means}
 1\le \E_{\mu} A[u]\le D/r,\qquad
 r\le \E_{\nu} A[v]\le D.
\end{equation}
Take independent $u\sim\mu$, $v\sim\nu$. For fixed $v$ take $A\in\Lo_v$. For fixed $u$ take $B\in\Hi_u$. Then $S_t(u,v)\le A[u]+t^2$ and $S_t(v,u)\ge B[v]/D+t^2$. The choices depend on just one variable and all sums are finite. By \eqref{eq:scale} and \eqref{eq:means},
\[
 \E H_u[v]\le1+\eps+\frac{D-r}{rt^2}\le1+2\eps,\qquad
 \E H_v[u]\ge1-\eps-\frac{D-r}{Dt^2}\ge1-2\eps .
\]
Let $u',v'$ be independent copies, independent also of $u,v$. Apply \eqref{eq:measure} to the direction variable of each form, holding its base fixed. This gives
\[
       \E H_u[u']=r^{-1}\E H_u[v],\qquad \E H_v[v']=r\E H_v[u].
\]
The two nonnegative gaps from \eqref{eq:sandwich} therefore satisfy
\begin{equation}\label{eq:extremes}
\begin{aligned}
 \E(D-H_v[v'])&\le D-r+2r\eps\le3D\eps,\\
 \E(DH_u[u']-1)&\le (D-r+2D\eps)/r\le3D\eps .
\end{aligned}
\end{equation}
Draw three independent samples from $\nu$. For some triple the sum of the six directed upper gaps over distinct indices is at most its expectation, hence at most $18D\eps$. Likewise there are two samples from $\mu$ with the two scaled lower gaps summing to at most $6D\eps$. These estimates do not depend on the support sizes.

Repeat with $\eps=1/n$ and take classes in $Y$. By \eqref{eq:diagtransfer} this gives the required triple and one lower pair. Transitivity of $\Lambda$ and invariance of the diagonal values move the first entry of the lower pair to any prescribed point.
\end{proof}

\subsection{Propagation in a plane}
\begin{proof}[Proof of Theorem~\ref{th:common}]
Work on $Y$ and suppose $D>1$. By \eqref{eq:ultraD} and \eqref{eq:sandwich},
\begin{equation}\label{eq:flip}
 H_x[y]=D\ \Longrightarrow\ \Lo_x\subseteq\Hi_y,\qquad
 H_x[y]=1/D\ \Longrightarrow\ \Hi_x\subseteq\Lo_y .
\end{equation}
For an upper pair $x,y$ choose $z$ with $y,z$ a lower pair by Lemma~\ref{lem:triangle}. Applying \eqref{eq:flip} in the two directions yields
\begin{equation}\label{eq:chain}
 \Lo_x\subseteq\Hi_y\subseteq\Lo_z,\qquad
 \Hi_z\subseteq\Lo_y\subseteq\Hi_x .
\end{equation}
Take any $A\in\Lo_x$ and $B\in\Hi_z$. The positive semidefinite form $A-B/D$ vanishes on the diagonal at $x$ and $z$. Cauchy--Schwarz puts $P=\Span\{x,z\}$ in its kernel. The inequalities $B/D\le N^2\le A$ force equality throughout $P$. Thus $\Lo_x\subseteq\Lo_p$ for every $p\in P\cap S_Y$.

By \eqref{eq:contactfield}, $V_p\subseteq V_x$ for every $p\in P\cap S_Y$. If $P$ has dimension two, join $x$ to $z$ along its unit circle by a finite chain with successive distances less than $\sigma$. At each step the new subspace lies in $V_x$, which by induction equals the preceding one. The local hypothesis \eqref{eq:N} gives equality. In dimension one, $z=\pm x$ and the contact sets already agree.

It follows that $x\in V_z$. Every member of $\Lo_z$ therefore agrees at $x$ with a member of the nonempty set $\Lo_x\subseteq\Lo_z$. In particular $\Lo_z=\Lo_x$, so \eqref{eq:chain} gives $\Lo_x=\Hi_y$ for every ordered upper pair $(x,y)$. For the triple $x,y,w$ in Lemma~\ref{lem:triangle}, use this equality for $(y,x)$ and $(w,x)$. Then $\Lo_y=\Hi_x=\Lo_w$. Choosing $A$ in this common set gives
\[
                        D=H_y[w]\le A[w]=1 ,
\]
a contradiction. Hence $D=1$, and any optimal form induces $N$.
\end{proof}

\section{Two-point rotation criteria}\label{sec:steps}
\subsection{An absolute scalar bound}
\begin{thm}\label{th:scalar}
Let $X$ be real with an almost transitive norm. Then $N$ is Hilbertian if and only if there are $r,c>0$ such that
\begin{equation}\label{eq:scalar}
 \gamma(x,z;y,f)\ge c
 \quad\bigl(x,z,y\in S_X,\ N(x-z)<r,\ f\in S_{X^*},\ f(y)=1\bigr).
\end{equation}
\end{thm}
The proof first derives \eqref{eq:quad}. The proof uses the group only to move one point and test one direction, so the next lemma holds with $G$ replaced throughout by any almost transitively acting subgroup.

For later use note the following integral estimate. For fixed $0\le a_0<a_1\le 1$ and fixed $L>0$, uniformly in $x,y\in S_X$,
\begin{equation}\label{eq:integral}
 \int_{a_0}^{a_1}D_{Lt}(x+sy,y)\,ds=O_L(t^2)\qquad(t\downarrow0).
\end{equation}
Indeed, for $l(s)=F(x+sy)$ and $h=Lt$ the integral equals
\[
 \int_0^h\bigl(l(a_1+u)-l(a_1-h+u)-l(a_0+u)+l(a_0-h+u)\bigr)\,du .
\]
For $h\le1$ the Lipschitz constant of $l$ on $[-1,2]$ is at most three. The integral is therefore at most $6h^2$.

\begin{lem}\label{lem:scalarquad}
Condition \eqref{eq:scalar} implies a quadratic upper bound. In fact it suffices that there be $r,\kappa>0$ such that for each $x\in S_X$ and $q\in S_{X^*}$ there is $v\in S_X$ with the following property. For every $z\in S_X$ with $N(z-x)<r$ there are isometries $g_i$ such that
\begin{equation}\label{eq:approxR}
                    g_i z\longrightarrow x,\qquad |q(g_i v)|\ge\kappa .
\end{equation}
\end{lem}
\begin{proof}
First suppose \eqref{eq:scalar} holds, with $c\le1$. By density of norm-attaining functionals, choose a norming pair $f,v$ with $\|f-q\|<c/4$, $N(v)=\|f\|=f(v)=1$. Apply \eqref{eq:scalar} from $z$ to $x$ with this pair to obtain $g_i z\to x$ and $|f(g_i v)|>3c/4$. Thus \eqref{eq:approxR} holds with $\kappa=c/2$.

Here is the density argument, in the spirit of \cite{Bollobas}. For $0<\lambda<c/8$ apply \eqref{eq:var} to $q$ on the closed unit ball $B_X$. The resulting $v$ satisfies $q(u)\le\lambda N(u)$ on $P=\R_+(B_X-v)$. The function
\[
              b\longmapsto\inf_{u\in P}\{\lambda N(b+u)-q(u)\}
\]
is sublinear since $P$ is a convex cone, and lies between $-\lambda N(b)$ and $\lambda N(b)$. A linear functional $\ell$ dominated by it satisfies $\|\ell\|\le\lambda$ and $\ell(-u)\le-q(u)$ for $u\in P$. Thus $q-\ell\ne0$ attains its maximum at $v$ on $B_X$. In particular $N(v)=1$ and normalization of $q-\ell$ gives $f$ with $\|f-q\|\le2\lambda$.

Assume now \eqref{eq:approxR}. Fix $t>0$ and $x,y\in S_X$ with $D_t(x,y)>0$. A subgradient $p$ of the continuous convex function $D_t(x,\cdot)$ at $y$ satisfies
\begin{equation}\label{eq:subgrad}
 p(y)\ge D_t(x,y),\qquad \|p\|-p(y)\le M(t)-D_t(x,y).
\end{equation}
These inequalities follow by testing at zero and on the unit ball. Take $q=p/\|p\|$ and choose $v$ by \eqref{eq:approxR}. Set $K=1/\kappa$. For each admissible $z$ choose $g_i$ as in \eqref{eq:approxR} and signs $\tau_i$ with $\tau_i q(g_i v)\ge\kappa$. Evenness and the subgradient inequality give
\[
 D_{Kt}(x,g_i v)=D_t(x,K\tau_i g_i v)
 \ge D_t(x,y)+\|p\|\bigl(K\tau_i q(g_i v)-q(y)\bigr)\ge D_t(x,y).
\]
Replacing $x$ by $g_i z$ on the left changes the value by $o(1)$ as $i\to\infty$ at fixed $t$, since $F$ is Lipschitz on bounded sets. Hence $D_{Kt}(z,v)\ge D_t(x,y)$.

The direction $v$ may differ from $y$, but is fixed before $z$ is chosen. We integrate along $v$. Fix $0<b<\min(1/4,r/3)$ and put $z=\widehat{x+sv}$ for $0\le s\le b$. Then $N(z-x)\le2s$. Scaling and monotonicity in the step give
\[
 D_{2Kt}(x+sv,v)\ge (1-b)^2D_t(x,y).
\]
Using \eqref{eq:integral} and taking the supremum gives $M(t)=O(t^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:scalar}]
A Hilbert norm satisfies \eqref{eq:scalar}. For $N(x-z)<1/2$ a rotation of the plane of $x,z$, extended by the identity, has $gx=z$ and $\|I-g\|=N(x-z)$, so $f(gy)>1/2$. When $x=z$ take the identity.

Conversely, assume \eqref{eq:scalar}. By Lemmas~\ref{lem:scalarquad} and~\ref{lem:dual}, $X$ and $E=X^{\uf}$ are uniformly smooth and uniformly convex. Put $\Gamma=G^{\uf}$. Choosing isometries coordinatewise with error at most $1/n$ in both the target and the scalar bound gives
\begin{equation}\label{eq:exactscalar}
 \begin{gathered}
 x,z,y\in S_E,\quad N(x-z)<r\\
 \Longrightarrow\quad
 \exists g\in\Gamma,\qquad gx=z,\quad |J(y)(gy)|\ge c .
 \end{gathered}
\end{equation}
Only the indices where the distance is below $r$ matter. By the same reasoning \eqref{eq:exactscalar} also holds on $Y=E^{\uf}$ for $\Lambda=\Gamma^{\uf}$.

We obtain the lower quadratic estimate by duality. On $E^*$ use the transitive group of adjoints $g^*$ for $g\in\Gamma$. Its transitivity follows from $g^*J(z)=J(g^{-1}z)$ and surjectivity of $J$ on the sphere. By uniform continuity of $J^{-1}$, sufficiently close unit functionals $J(z),J(x)$ have $N(x-z)<r$. A third unit functional has the form $J(y)$ and its unique norming vector in $E^{**}$ is $y$, by reflexivity and strict convexity. For the $g$ of \eqref{eq:exactscalar},
\[
           g^*J(z)=J(x),\qquad |(g^*J(y))(y)|=|J(y)(gy)|\ge c .
\]
Thus Lemma~\ref{lem:scalarquad} applies to $E^*$ with this group. Lemma~\ref{lem:quad} now gives $D(E)<\infty$.

Condition (R) on $E$ follows by taking $v=J^{-1}(f)$ in \eqref{eq:exactscalar}. For (N), suppose $V_p\subsetneq V_q$ with $N(p-q)<r$ in $Y$. By Hahn--Banach choose a norm-one functional on $V_q$ annihilating $V_p$, and extend it to $f\in S_{Y^*}$. Since $V_q$ is reflexive, take $y\in S_{V_q}$ with $f(y)=1$. Smoothness gives $f=J(y)$. Every $g\in\Lambda$ with $gq=p$ has $gy\in V_p$, contrary to \eqref{eq:exactscalar}. Theorem~\ref{th:rigid} gives $D(E)=1$, and the conclusion restricts to the constant copy of $X$.
\end{proof}

\subsection{From one step to a scalar bound}
\begin{lem}\label{lem:onestep}
If $B(a)<1$ for some $0<a<1$, then $X$ has a quadratic upper bound and is uniformly convex.
\end{lem}
\begin{proof}
Put $\beta=B(a)$ and choose $\beta<\theta<1$. For unit $x,y$ orient $y$ so that some $f\in S_{X^*}$ has $f(y)=1$ and $f(x)\ge0$. This is possible by reversing $y,f$ together. For $a/2\le s\le a$ choose $1\le\lambda\le1+(a-s)/s$ with
\[
                        N\bigl(\lambda(x+sy)-x\bigr)=a .
\]
At the left endpoint the norm is $s$, and at the right endpoint evaluation by $f$ gives at least $a$. The vector $v=(\lambda(x+sy)-x)/a$ is a unit vector with $\widehat{x+av}=\widehat{x+sy}$ and
\[
      N(v-y)\le\frac{a-s}{a}+\frac{(a-s)(1+a)}{as}.
\]
It follows from $N(gy-y)\le N(gv-v)+2N(v-y)$ that $b_s(x,y)<\theta$ on a fixed interval $a-\delta\le s\le a$ with $\delta>0$ independent of $x,y$ in this orientation.

For $t>0$ choose $x,y$ with $D_t(x,y)\ge(1+\theta)M(t)/2$. The choice of sign of $y$ is free by evenness. If $N(w-y)\le\theta$, convexity in the direction gives
\[
 D_t(x,y)\le (1-\theta)D_{t/(1-\theta)}(x,w)+\theta M(t).
\]
Here the two directions in the convex combination are $w/(1-\theta)$ and $(y-w)/\theta$. Consequently $D_{t/(1-\theta)}(x,w)\ge M(t)/2$. For each $s$ in the interval choose $g_i x\to\widehat{x+sy}$ with $N(g_i y-y)<\theta$, and use $w=g_i^{-1}y$. After applying $g_i$ and passing to the limit at fixed $t$, scaling gives
\[
 D_{(1+a)t/(1-\theta)}(x+sy,y)\ge(1-a)^2 M(t)/2 .
\]
The lower bound holds on the whole interval without selecting the isometries measurably. Integrate and use \eqref{eq:integral}. Lemma~\ref{lem:dual} gives uniform convexity.
\end{proof}

\subsection{A positive scalar bound and a quadratic penalty}\label{sub:penalty}
The step condition will give a lower bound with a fixed sign. We give a direct argument in this case. It uses no differentiation theorem for Lipschitz functions. For $r,c>0$ the condition is
\begin{equation}\label{eq:positive}
 \begin{gathered}
 x,z,y\in S_X,\quad N(x-z)<r,\quad f\in S_{X^*},\quad f(y)=1,\quad\eps>0\\
 \Longrightarrow\quad\exists g\in G,\qquad N(gx-z)<\eps,\quad f(gy)\ge c .
 \end{gathered}
\end{equation}

\begin{prop}\label{prop:penalty}
Suppose a real Banach space satisfies \eqref{eq:quad} and \eqref{eq:positive}. There is a constant $K$ depending only on $C,r,c$ such that
\begin{equation}\label{eq:secondJ}
      \|J(p+h)+J(p-h)-2J(p)\|\le K N(h)^2
                  \qquad(p\in S_X,\ h\in X).
\end{equation}
\end{prop}
\begin{proof}
Write $L(p,h)=J(p+h)+J(p-h)-2J(p)$. Fix $p,h$ with $L(p,h)\ne0$ and choose $y\in S_X$ norming this functional, by reflexivity. We want an upper estimate for $L(p,h)$ on a vector where it is positive and large. Near a maximum of $q\mapsto J(q)y$ with a quadratic penalty, an upper estimate is available in every direction.

Set $d=\min(1/4,r/4)$ and $M=(2C+1)/d$. For $0<\delta<d$ choose $q$ such that
\[
 P(z)=J(z)y-MN(z-p)^2,\qquad P(z)\le P(q)+\delta\quad(z\in X).
\]
Indeed $P(z)-P(p)\le 2C N(z-p)-MN(z-p)^2$ by Lemma~\ref{lem:quad}. Thus $P$ is bounded above and the right side is at most $-d$ when $N(z-p)\ge d$. Hence $N(q-p)<d$, $1/2\le s=N(q)\le2$ and $N(\widehat q-p)<r$. Adding the inequalities at $q\pm k$ and using \eqref{eq:quad} gives
\[
                       L(q,k)y\le 2MC N(k)^2+2\delta .
\]
Apply \eqref{eq:positive} with source $\widehat q$, target $p$, test vector $y$, functional $L(p,h)/\|L(p,h)\|$ and accuracy $\delta$. Put $k=sg^{-1}h$. By equivariance and homogeneity,
\[
        L(g\widehat q,h)(gy)=s^{-1}L(q,k)y\le4MC N(h)^2+4\delta .
\]
The left side differs from $L(p,h)(gy)$ by at most $8C\delta$. Since $L(p,h)(gy)\ge c\|L(p,h)\|$, letting $\delta\downarrow0$ proves \eqref{eq:secondJ} with $K=4MC/c$. An absolute value in \eqref{eq:positive} would not suffice for this last comparison.
\end{proof}

\begin{cor}\label{cor:positive}
If the norm is almost transitive and \eqref{eq:positive} holds, it is Hilbertian.
\end{cor}
\begin{proof}
One can use Theorem~\ref{th:scalar} directly. Here is a proof via Proposition~\ref{prop:penalty}. By Lemma~\ref{lem:scalarquad} we have \eqref{eq:quad}. We can also apply the lemma to $X^*$. Indeed, take nearby $J(x),J(z)$ in the dual sphere and any $J(y)$ there. By Lemma~\ref{lem:dual}, $N(x-z)<r$ for sufficiently close dual points and the unique norming vector of $J(y)$ in the bidual is $y$. Apply \eqref{eq:positive} to $z,x,y,J(y)$, in this order. Then $g^*J(x)=J(g^{-1}x)$ approaches $J(z)$ and $(g^*J(y))(y)\ge c$. Thus Lemma~\ref{lem:quad} gives $D(X)<\infty$.

Put $P_t(x,y)=D_t(x,y)/t^2$ for $t>0$. With $L$ as in the preceding proof, its derivative in $x$ is $L(x,ty)/t^2$. By homogeneity, \eqref{eq:secondJ} gives $\|L(x,h)\|\le K N(h)^2/N(x)$ for $x\ne0$. Integration along a segment on which the norm is at least $1/2$ gives
\begin{equation}\label{eq:base}
 |P_t(x,y)-P_t(z,y)|\le 2K N(y)^2 N(x-z)
 \qquad(N(x)=1,\ N(x-z)\le 1/2).
\end{equation}
For $x,y\in S_X$ and $t\le1/2$ use
\[
 4P_{2t}(x,y)=2P_t(x,y)+P_t(x+ty,y)+P_t(x-ty,y)
\]
to get $|P_{2t}(x,y)-P_t(x,y)|\le Kt$. Summing at successive dyadic scales shows that $Q_x(y)=\lim_{n\to\infty}P_{2^{-n}}(x,y)$ exists and
\begin{equation}\label{eq:rate}
      |P_{2^{-n}}(x,y)-Q_x(y)|\le K2^{-n}\qquad(x,y\in S_X).
\end{equation}
For arbitrary $y$ the same argument works once $t N(y)\le1/2$, with $KtN(y)^3$ in the one-step estimate. Thus the convergence is uniform on bounded sets of directions. In particular $Q_x$ is continuous. For all $u,v$ we have
\begin{equation}\label{eq:four}
 P_t(x,u+v)+P_t(x,u-v)=2P_t(x,u)+P_t(x+tu,v)+P_t(x-tu,v).
\end{equation}
This identity follows by expanding the central differences. By \eqref{eq:base} the limit satisfies the parallelogram law. The polarization $(Q_x(u+v)-Q_x(u)-Q_x(v))/2$ is symmetric and satisfies Jensen's equation in each argument, with value zero at zero. Continuity gives real bilinearity. Now \eqref{eq:rate} gives \eqref{eq:scale}.

Finally, \eqref{eq:positive} passes to exact moves on $X^{\uf}$ by using errors $1/n$. The Hahn--Banach argument at the end of the proof of Theorem~\ref{th:scalar}, now on this single ultrapower, gives (N). Apply Theorem~\ref{th:common}.
\end{proof}

\subsection{Two moves with the same target}
\begin{proof}[Proof of Theorem~\ref{th:B}]
Assume $\inf_a B(a)\le1/2$. Some step has $B(a)<1$, so Lemma~\ref{lem:onestep} applies. Uniform convexity supplies $\eta,c>0$ such that
\begin{equation}\label{eq:margin}
 y,w\in S_X,\quad f\in S_{X^*},\quad f(y)=1,\quad
 N(w-y)\le1+\eta\quad\Longrightarrow\quad f(w)\ge c .
\end{equation}
Otherwise take $N(w_n-y_n)\le1+1/n$ and $f_n(w_n)<1/n$ for norming pairs $y_n,f_n$. Both $y_n$ and $(y_n-w_n)/(1+1/n)$ are in the closed unit ball and their evaluations by $f_n$ tend to one. Uniform convexity makes their distance tend to zero, contradicting $N(w_n)=1$.

Now fix a step $a$ with $2B(a)<1+\eta/2$. Given $x,z,y\in S_X$, put $d=N(x-z)<a/2$. Orient $y$ as in Lemma~\ref{lem:onestep}, which leaves its displacement unchanged. Let $b=x+(a-d)y$. For $u=x,z$ we have
\[
       N(b-u)\le a,\qquad f(b)\ge a-d,\qquad f(b-u)\ge a-2d .
\]
Hence $N(\lambda_u b-u)=a$ for some $1\le\lambda_u\le 1+2d/(a-d)$. Each $v_u=(\lambda_u b-u)/a$ is a unit vector and
\[
 \widehat{u+av_u}=\widehat b,\qquad
 N(v_u-y)\le \omega_a(d):=\frac{2d}{a}+\frac{2d(1+a)}{a(a-d)} .
\]
The common target is essential. Take $g_i x,h_i z\to\widehat b$ with displacements on $v_x,v_z$ respectively at most $B(a)+1/i$. Then
\[
 h_i^{-1}g_i x\longrightarrow z,\qquad
 \limsup_i N(h_i^{-1}g_i y-y)\le 2B(a)+4\omega_a(d).
\]
Since $a$ has been fixed, the last bound is strictly below $1+\eta$ for all sufficiently small $d$, uniformly in the triple. Return to the original sign of $y$. Formula \eqref{eq:margin} applies to every functional norming it, giving \eqref{eq:positive}. Corollary~\ref{cor:positive} finishes the implication. Conversely a plane rotation gives $B(a)\le2a$ for Hilbert norms, since $N(\widehat{x+ay}-x)\le 2a$.
\end{proof}

\subsection{Two tests of the step condition}
\begin{ex}\label{ex:hilbert}
In a real Hilbert space of dimension at least two,
\begin{equation}\label{eq:hilbertstep}
                    B(a)=\sqrt{2-2\sqrt{1-a^2}} .
\end{equation}
Indeed, put $s=\langle x,y\rangle$ and $p=\widehat{x+ay}$. For any $g$ with $gx=p$ we have $\langle gy,p\rangle=s$. Among unit vectors with this constraint, the largest inner product with $y$ is
\[
 s\langle p,y\rangle+\sqrt{1-s^2}\sqrt{1-\langle p,y\rangle^2}
                   =\frac{1+as}{\sqrt{1+2as+a^2}} .
\]
This follows by aligning the orthogonal components. An isometry realizes the resulting pair since the two Gram matrices agree, and approximate targets give no improvement by continuity of the bound in $p$. The derivative of the last expression with respect to $s$ is $a^2(s+a)/(1+2as+a^2)^{3/2}$. Its minimum occurs at $s=-a$. This proves \eqref{eq:hilbertstep}. Thus $B(a)\le1/2$ precisely when $a\le\sqrt{15}/8$. In dimension one, $B(a)=0$ for every $a$.
\end{ex}

\begin{ex}\label{ex:L4}
In real $L^4[0,1]$, take disjointly supported unit vectors $x,y$. For each $0<a<1$,
\[
          b_a(x,y)=2^{1/4},\qquad \gamma(x,\widehat{x+ay};y,J(y))=0 .
\]
For completeness, unit interval-step functions which are nonzero almost everywhere are dense in the sphere. For two such functions $u,v$ let $U(t)=\int_0^t |u|^4$, define $V$ similarly and put $h=U^{-1}\circ V$. The change of variable $h$ is piecewise linear with positive slopes. Then $w\mapsto v(w\circ h)/(u\circ h)$ is a surjective linear isometry sending $u$ to $v$, by $h'=|v|^4/|u\circ h|^4$ almost everywhere. This proves almost transitivity.

All isometries preserve disjointness by the identity
\[
 N(u+v)^4+N(u-v)^4-2N(u)^4-2N(v)^4=12\int_0^1 u^2v^2 .
\]
If $g_i x\to p=\widehat{x+ay}$, put $A_i=\{g_i y\ne0\}$ modulo null sets. Then $N(p1_{A_i})\le N(p-g_i x)\to0$. Since $|p|\ge a|y|/N(x+ay)$, also $N(y1_{A_i})\to0$. Splitting over $A_i$ and its complement gives $N(g_i y-y)^4\to2$, and H\"older's inequality gives $J(y)(g_i y)=\int y^3g_i y\to0$. This computation concerns a particular pair and gives a lower bound for $B(a)$.
\end{ex}

\subsection{Compactness of pairs}
\begin{proof}[Proof of Theorem~\ref{th:A}]
Suppose first that pairs are compact modulo isometries. We prove that, given $\delta>0$, there exists $r>0$ such that for any $x,z,y\in S_X$ with $N(x-z)<r$,
\begin{equation}\label{eq:tp}
 \forall\eps>0\quad\exists g\in G,\qquad
                   N(gx-z)<\eps,\qquad N(gy-y)<\delta .
\end{equation}

\emph{The local assertion.} Fix $x,y$. Take a dense sequence $(v_i)$ in $X$. By transitivity the sets
\[
             \{gx:g\in G,\ N(gy-v_i)<\delta/2\}
\]
cover $S_X$. By Baire's theorem the closure of one of them contains an open ball in the sphere. Pick a point $kx$ of the set inside that ball, with $N(ky-v_i)<\delta/2$. For $z$ close to $x$ we can approximate $kz$ by $gx$ in this same set. Then $k^{-1}g$ gives \eqref{eq:tp} with a radius depending on $x,y$.

If the radius cannot be chosen uniformly, take violating triples $(x_n,z_n,y_n)$ with $N(x_n-z_n)\to0$ and target accuracies $\eps_n>0$. Pass to a subsequence and make simultaneous moves so that $x_n,z_n\to x$ and $y_n\to y$. This leaves the failure unchanged by conjugation. For large $n$ apply the local assertion at $x,y$ to find $u_n,v_n\in G$ sending $x$ within $\eps_n/2$ of $x_n,z_n$, respectively, while moving $y$ by less than $\delta/4$. Then $v_nu_n^{-1}$ sends $x_n$ within $\eps_n$ of $z_n$ and moves $y_n$ by at most $2N(y_n-y)+\delta/2<\delta$. This contradiction proves \eqref{eq:tp}.

Since $N(\widehat{x+ay}-x)\le 2a$, it follows that $B(a)\to0$ as $a\downarrow0$. At this point Theorem~\ref{th:B} suffices. We give a direct argument as well. It shows how compactness supplies a common quadratic approximation without a differentiability theorem for Lipschitz functions.

\emph{Quadratic bounds.} Lemma~\ref{lem:onestep} gives the upper bound. In fact, \eqref{eq:tp} with $\delta=1/2$ suffices. For $x,y$ with $D_t(x,y)\ge 3M(t)/4$ use the convexity argument there with $\theta=1/2$ for all $z=\widehat{x+sy}$, $0\le s\le b<\min(1/4,r/3)$. This gives $D_{4t}(x+sy,y)\ge M(t)/8$. Use \eqref{eq:integral}.

The continuous surjection $J:S_X\to S_{X^*}$ intertwines $g$ with $(g^{-1})^*$. Hence $X^*$ is separable, its sphere is transitive, and its pairs are compact modulo isometries. Apply the same upper estimate on $X^*$. Lemma~\ref{lem:quad} gives $D(X)<\infty$ and constants $C,c>0$ with $ct^2N(y)^2\le D_t(x,y)\le Ct^2 N(y)^2$ for all $x,y$.

\emph{Passing to quadratic forms.} Put $P_t(x,y)=D_t(x,y)/t^2$ for $t>0$. Since $J$ is $C$-Lipschitz, the derivative of $P_t(x,\cdot)$ at $y$ is $(J(x+ty)-J(x-ty))/t$ and has norm at most $2CN(y)$. Thus $P_t$ is uniformly Lipschitz in $y$ on each bounded ball, independently of $x,t$. On $S_X$ the functions are also equicontinuous in $x$, uniformly over bounded $y$. Indeed, apply \eqref{eq:tp} to $\widehat y$ when $y\ne0$, use $P_t(gx,gy)=P_t(x,y)$ and let $\eps\to0$ at fixed $t$. For example, on $S_X^2$ this gives $|P_t(x,y)-P_t(z,y)|\le 2C\delta$ whenever $N(x-z)<r$.

Let $Q_x(y)=\lim_{\uf}P_{1/n}(x,y)$ for $x\in S_X$. The same limit holds if the base point varies with $n$ and tends to $x$. For points off the sphere use $P_t(z,y)=N(z)^2P_t(\widehat z,y/N(z))$. Now \eqref{eq:four} gives the parallelogram law for $Q_x$. By the polarization argument following that identity, $Q_x$ is the diagonal of a bounded symmetric bilinear form.

On $S_X^2$ the ultralimit is uniform. Indeed, cover the space of pairs modulo isometries by finitely many balls small enough for equicontinuity, and use the defining inequalities of the ultralimit at their centres simultaneously. Both the limit and the approximating functions are invariant under simultaneous moves. This gives \eqref{eq:scale}.

Finally, \eqref{eq:tp} with $\delta=1/2$ gives exact moves on $X^{\uf}$ with displacement at most $1/2$ on any one prescribed unit vector. Use unit representatives and target errors tending to zero. A strict inclusion in \eqref{eq:N} would, by Riesz's lemma, give a unit vector in the larger space at distance greater than $1/2$ from the smaller. Moving the corresponding base points from the larger to the smaller space contradicts the displacement estimate. Theorem~\ref{th:common} now applies.

Conversely, in Hilbert dimension at least two, pass to a subsequence on which $s_n=\langle x_n,y_n\rangle$ converges. Each pair can be sent to $(e_1,s_n e_1+\sqrt{1-s_n^2}\,e_2)$ for fixed orthonormal vectors $e_1,e_2$. In dimension one the sphere is finite.
\end{proof}

\section{Stabilizer algebras and operator approximation}\label{sec:operators}
Throughout this and the next section $X$ is separable, $N$ is transitive, $G=\Iso(X)$ and $e\in S_X$ is fixed. We use \eqref{eq:algebra}. First we prove the distance assertion in Theorem~\ref{th:C}.

We recall the topological facts used here and below. For separable $X$, every norm-bounded closed operator ball centred at zero is Polish in the strong operator topology. Its elements are encoded by values on a countable dense set. The uniform bound allows pointwise limits on this set to extend to bounded linear operators with the same bound, giving a closed coding in a countable product of copies of $X$. Coding $g$ together with $g^{-1}$ gives a closed subset of two unit balls, since multiplication is jointly strongly continuous on bounded sets. Moreover $g_n\to g$ strongly in $G$ implies strong convergence of the inverses by $N(g_n^{-1}x-g^{-1}x)=N(x-g_ng^{-1}x)$. Thus $G$ is Polish. When $N$ is transitive, Effros's theorem \cite[Theorem 2.1]{Effros} makes $g\mapsto gx$ an open map onto $S_X$ for each $x\in S_X$. In particular, if $x_j\to x$ in the sphere, there are $u_j\to I$ strongly with $u_j x=x_j$, by using a decreasing neighbourhood basis at $I$.

\begin{thm}\label{th:distance}
If $N$ is Hilbertian, each $g\in G$ differs from an element of $K_e$ by an operator of rank at most one. Otherwise,
\begin{equation}\label{eq:distance}
                \dist(g,\M_e)=1
\end{equation}
on a comeagre subset of $G$.
\end{thm}

In the Hilbert case, put $w=ge-e$. If $w=0$ take $k=g$. Otherwise let $u=I-2\langle\cdot,w\rangle w/N(w)^2$. Then $uge=e$, so $k=ug$ works. In finite dimension the group is compact and averaging an inner product over the group gives an invariant inner product. Transitivity makes its diagonal constant on the sphere and rescaling gives $N^2$. We may henceforth assume infinite dimension.

\subsection{Separation when a quadratic bound fails}
The next argument gives pairwise information as well as distance from the origin. It uses no Hilbert space structure.

\begin{prop}\label{prop:rough}
If either $X$ or $X^*$ fails to have a quadratic upper bound, then \eqref{eq:distance} holds on a comeagre subset of $G$. In addition, for each integer $b\ge2$, a comeagre set of tuples $(g_1,\ldots,g_b)\in G^b$ satisfies
\begin{equation}\label{eq:tuple}
 \left\|Q_e\left(\sum_{j=1}^b a_jg_j\right)\right\|
             \ge\max_{1\le j\le b}|a_j|\qquad(a_1,\ldots,a_b\in\R).
\end{equation}
\end{prop}
\begin{proof}
Suppose first that \eqref{eq:quad} fails on $X$. Choose $t_n\downarrow0$ with $M(t_n)/t_n^2\to\infty$ and set $m_n=M(t_n)$. By transitivity we can take $y_n\in S_X$ with $D_{t_n}(e,y_n)/m_n\to1$ and $D_{t_n}(e,y_n)\ge m_n/2$. Let $p_n$ be a subgradient of $D_{t_n}(e,\cdot)$ at $y_n$ and $q_n=p_n/\|p_n\|$. By \eqref{eq:subgrad}, $q_n(y_n)\to1$. Testing the subgradient inequality at $\pm Rv$ gives
\begin{equation}\label{eq:test}
 R|q_n(v)|\le 1+2D_{Rt_n}(e,v)/m_n
                      \qquad(R>0,\ v\in S_X).
\end{equation}

\emph{Fixed directions.} We show $q_n\to0$ weak-star. First, for each fixed $L>0$, $M(Lt)=O_L(M(t))$ as $t\downarrow0$. Indeed,
\[
 D_{2t}(x,v)=D_t(x+tv,v)+D_t(x-tv,v)+2D_t(x,v).
\]
For unit $x,v$ and $0<t<1/2$ each of the first two terms is at most $(1+t)^2 M(t/(1-t))$. The functions $D_s(x,v)$ are uniformly Lipschitz in $0\le s\le1$ for such $x,v$. Hence $M(t/(1-t))\le M(t)+O(t^2)$ and $M(t)\ge t^2$ gives the doubling estimate. Iterate and use monotonicity.

Fix $v\in S_X$ and $0<\theta<1/2$. By openness of the orbit map there is $0<d<1/4$ such that, for $x_s=e+sv$ and $0\le s\le d$, some $h_s\in G$ satisfies $h_s\widehat{x_s}=e$ and $N(h_s v-v)\le\theta$. Convexity in the direction, as in Lemma~\ref{lem:onestep}, gives
\[
 \begin{aligned}
 D_{Lt}(e,v)
 &\le (1-\theta)D_{Lt/(1-\theta)}(e,h_s v)+\theta M(Lt)\\
 &\le 4D_{4Lt}(x_s,v)+\theta M(Lt).
 \end{aligned}
\]
The second line uses $3/4\le N(x_s)\le5/4$ and homogeneity. Integrate over $[0,d]$, divide by $d m_n$ at $t=t_n$ and use \eqref{eq:integral}. The upper limit of $D_{Lt_n}(e,v)/m_n$ is bounded by $C_L\theta$ with $C_L$ independent of $d,\theta$. Let $\theta\downarrow0$, then use \eqref{eq:test} for each fixed $R$ and finally let $R\to\infty$. This proves weak-star convergence.

\emph{Variable base points.} For each finite $b\ge1$ there is a comeagre set of $(z_1,\ldots,z_b)\in S_X^b$ along which we can choose a common subsequence of indices $n$ such that
\begin{equation}\label{eq:kill}
     \max_{1\le j\le b}\ \sup_{h z_j=e}|q_n(hy_n)|\longrightarrow0 .
\end{equation}
For an integer $k\ge1$ require that for some $n\ge k$,
\[
         D_{Rt_n}(z_j,y_n)<m_n/k
               \qquad(1\le j\le b,\ R=1,\ldots,k).
\]
This condition is open and dense. In any nonempty product of open patches choose $x_j$ in the respective patches. Take $0<d<1/4$ small enough that $\widehat{x_j+sy_n}$ stays in the corresponding patch for every $n$ and $0\le s\le d$. At those points the differences on the left are bounded by $4D_{2Rt_n}(x_j+sy_n,y_n)$. By \eqref{eq:integral} the integral of the sum of these bounds divided by $m_n$ tends to zero. A single $s$ therefore works for every $j,R$ when $n$ is large. Intersect the open dense conditions over $k$ and take an increasing subsequence, choosing each new $k$ larger than the preceding $n$. For $h z_j=e$, $D_{Rt_n}(e,h y_n)=D_{Rt_n}(z_j,y_n)$. Formula \eqref{eq:test} first for fixed integer $R$ and then as $R\to\infty$ gives \eqref{eq:kill}.

\emph{Testing the quotient.} Fix $1\le i\le b$. The map
\[
    (g_1,\ldots,g_b)\longmapsto
                  \bigl(g_i e,(g_i g_j^{-1}e)_{j\ne i}\bigr)
\]
is an open continuous surjection onto $S_X^b$. Indeed the corresponding change of group coordinates is a homeomorphism, followed by open orbit maps. Pulling back the preceding countable intersection of open dense sets preserves that property. For a tuple in the pullback take the indicated subsequence and set $v_n=g_i^{-1}y_n$. Then
\[
 q_n(g_i v_n)\to1,\qquad q_n(g_jv_n)\to0\ (j\ne i),\qquad
                  \sup_{k\in K_e}|q_n(k v_n)|\to0 .
\]
In fact $g_jg_i^{-1}$ sends $g_i g_j^{-1}e$ to $e$, and $kg_i^{-1}$ sends $g_i e$ to $e$. Weak-star convergence of the bounded $q_n$ is uniform on compact sets by finite nets, so $q_n(Cv_n)\to0$ for every compact $C$. By norm approximation $q_n(Tv_n)\to0$ for every $T\in\M_e$. Testing $\sum_j a_jg_j-T$ gives the lower bound $|a_i|$. Intersect over the finitely many $i$, allowing each its own subsequence. This proves \eqref{eq:tuple}, and the same proof at $b=1$ gives \eqref{eq:distance} since $0\in\M_e$.

\emph{The dual case.} If only $X^*$ lacks the bound, Lemma~\ref{lem:dual} makes $J$ a homeomorphism of the two spheres. In particular $X^*$ is separable. The map $g\mapsto g^*$ is an anti-isomorphism from $G$ onto $\Iso(X^*)$ by reflexivity. It is a homeomorphism in the strong topologies by $g^*J(v)=J(g^{-1}v)$ and continuity of both $J$ and $J^{-1}$ on the spheres. The dual action is transitive. Adjoints send $K_e$ into the stabilizer of $J(e)$ and compact operators to compact operators. Hence the norm of the class of $T$ modulo $\M_e$ is at least that of $T^*$ modulo $\M_{J(e)}$ on the dual. Apply the result just proved on $X^*$ and pull it back along the homeomorphism.
\end{proof}

\subsection{Inverting a sum of rotations modulo finite rank}
Suppose both quadratic upper bounds hold. By Lemma~\ref{lem:quad}, $D(X)<\infty$. Effros's theorem and the last part of Lemma~\ref{lem:scalar} give the scalar derivatives at every nonzero point of $X$. By \eqref{eq:cov} and \eqref{eq:sandwich} the symmetric part of $H_e$ is an equivalent inner product for which $K_e$ is orthogonal. Write $\dagger$ for the adjoint and $\|\cdot\|_H$ for the operator norm relative to this inner product. The norm-closed unital algebra
\[
             \A_e=\overline{\Span_{\R}K_e}^{\,\|\cdot\|}
\]
is closed under $\dagger$ since $k^\dagger=k^{-1}$ for $k\in K_e$ and the two operator norms are equivalent. The same holds for $\M_e$ by compactness of adjoints. Only the stabilizer needs to preserve this auxiliary inner product.

For $p,q\in S_X$ write
\[
  \W(p,q)=\Span_{\R}\{h\in G:hp=q\},\qquad
  d(p,q)=\inf_{T\in\W(p,q),\,C\in\K(X)}\|I-T-C\|.
\]
If $p=ge$, then $\W(p,e)=(\Span_{\R}K_e)g^{-1}$. Right multiplication by $g$ preserves operator norms and compactness, whence
\begin{equation}\label{eq:d}
                      d(ge,e)=\dist(g,\M_e).
\end{equation}
Suppose $\{g:\dist(g,\M_e)<1\}$ is nonmeagre. Since the orbit map is an open continuous surjection, the inverse image of a meagre set is meagre. A countable union argument now gives $0<r<1$, a nonmeagre set $P\subset S_X$, and choices
\begin{equation}\label{eq:branch}
 T_p\in\W(p,e),\qquad T_p=A_p+C_p,\qquad
 \|I-A_p\|\le r,\qquad C_p\in\K(X)\quad(p\in P).
\end{equation}
Indeed, use the levels $d(p,e)<1-1/j$ and absorb the sign of the compact error into $C_p$. Let $B_p=A_p^{-1}$, so $\|B_p\|\le(1-r)^{-1}$.

\begin{lem}\label{lem:reverse}
For each $p\in P$ there is $S_p\in\overline{\W(e,p)}^{\,\|\cdot\|}$ such that
\[
           P_p=I-S_pT_p\ \text{has finite rank},\qquad
           L_p=S_p-B_p\in\K(X).
\]
\end{lem}
\begin{proof}
Choose $u\in G$ with $up=e$. Then $M=T_pu^{-1}\in\A_e$ differs from an invertible operator by a compact one. Its kernel is finite-dimensional, and $M$ is bounded below on $(\ker M)^\perp$ for the auxiliary inner product. In fact, after multiplying on the left by an invertible operator we have $I+C$ with $C$ compact. On its kernel the identity is compact. A sequence of unit vectors in the orthogonal complement with $(I+C)x_n\to0$ would have a convergent subsequence by compactness of $C$, giving a unit vector in both spaces.

Since $X$ is infinite-dimensional, this complement is nonzero and $M\ne0$. Let $b>0$ be a lower bound in Hilbert norm on this complement and $0<s<2/\|M\|_H^2$. Expanding the norm square shows that $I-sM^\dagger M$ has squared norm there at most $1-s(2-s\|M\|_H^2)b^2<1$. Since the range of $M^\dagger$ lies in the complement, the series
\[
              R=s\sum_{j=0}^\infty (I-sM^\dagger M)^j M^\dagger
\]
converges in norm in $\A_e$. By telescoping, $RM$ is the orthogonal projection onto $(\ker M)^\perp$. Set $S_p=u^{-1}R$. Then $S_p$ belongs to the asserted closure, $I-S_pT_p=u^{-1}(I-RM)u$ has finite rank, and
\[
          S_p-B_p=(S_p T_p-I-S_p C_p)B_p
\]
is compact.
\end{proof}

\subsection{Cancellation on a dense subset}
Fix $\eta>0$ so small that
\begin{equation}\label{eq:eta}
                           (1+r)\eta<1-r .
\end{equation}

\begin{lem}\label{lem:cancel}
There are a nonempty relatively open set $U\subset S_X$, a dense subset $P_0\subset U$ contained in $P$, an integer $m\ge1$ and $L\ge1$ such that for every $p,q\in P_0$ one may choose
\begin{equation}\label{eq:sum}
 \begin{gathered}
 R_{q,p}=\sum_{j=1}^m a_jg_j,\qquad
 g_j\in G,\quad g_j q=p,\quad |a_j|\le L,\\
                       \|R_{q,p}-B_p A_q\|\le\eta .
 \end{gathered}
\end{equation}
\end{lem}
\begin{proof}
A nonmeagre set covered by countably many sets has nonmeagre intersection with at least one of them. We repeatedly restrict $P$ in this way, without any measurability assumptions on the choices. First obtain a common bound $M\ge1$ on $\|S_p\|,\|T_p\|,\|L_p\|$ and hence $\|B_p\|\le2M$. Choose $\delta>0$ with $(8M+4)\delta<\eta$. Take $\widetilde S_p\in\W(e,p)$ within $\delta$ of $S_p$. Restrict again to bound the lengths and the absolute coefficients of fixed finite representations of both $T_p$ and $\widetilde S_p$.

The space $\K(X)$ is norm separable here. Indeed $X$ is isomorphic to a separable Hilbert space, and the projections onto initial basis segments converge uniformly on compact sets. Applying these projections to the range and then to the range of the adjoint approximates a compact operator by finite matrices, which admit rational approximations. We can therefore arrange that for fixed compact $C_0,L_0,P_*$,
\[
             \|C_p-C_0\|,\quad\|L_p-L_0\|,\quad\|P_p-P_*\|<\delta .
\]
Since $L_0T_p$ is compact, one more restriction gives $\|L_0T_q-L_0T_p\|<\delta$ for every two remaining indices. The remaining set is dense in some nonempty open patch, for otherwise it would be nowhere dense.

As $h\to I$ strongly in $G$, $h^*\to I$ strongly by the duality formula in Lemma~\ref{lem:quad}. Uniform convergence on the compact closure of $P_*^*(B_{X^*})$ gives $\|P_*(h-I)\|\to0$. Choose a neighbourhood $W$ of $I$ such that $\|P_*(h-I)\|<\delta$ on $WW^{-1}$. Fix a point $u$ of the patch and intersect the patch with $Wu$, which is open by Effros's theorem. Call this new set $U$ and the remaining dense subset in it $P_0$. Given $p,q\in P_0$, take $h\in WW^{-1}$ with $hq=p$.

The required sum is
\begin{equation}\label{eq:correctedR}
 R_{q,p}=\widetilde S_p T_q+(I-\widetilde S_p T_p)h .
\end{equation}
In the first product every term sends $q$ to $e$ and then to $p$. In the second, each term of $\widetilde S_p T_p$ fixes $p$, so composing on the right with $h$ gives the same endpoints. The bounds on lengths and coefficients therefore yield $m,L$ in \eqref{eq:sum}, padding by zero coefficients if necessary.

Before replacing $S_p$ by its finite approximation we have the exact identity
\[
 \begin{aligned}
 S_pT_q+P_p h-B_p A_q
 &=S_p(T_q-T_p)-B_p(A_q-A_p)+P_p(h-I)\\
 &=L_p(T_q-T_p)+B_p(C_q-C_p)+P_p(h-I).
 \end{aligned}
\]
The three terms have norms at most $(2M+1)\delta$, $4M\delta$ and $3\delta$, respectively, by inserting $L_0,C_0,P_*$ and using $\|h-I\|\le2$. The replacement costs at most $\delta\|T_q-T_p h\|\le2M\delta$. This proves \eqref{eq:sum}.
\end{proof}

\subsection{Verifying the two geometric conditions}
\begin{proof}[Completion of the proof of Theorem~\ref{th:distance}]
We continue under \eqref{eq:branch} and apply Theorem~\ref{th:rigid} with $E=X$ and $\Gamma=G$. First fix $p\in P_0$ and $f\in S_{X^*}$. Take $v\in S_X$ norming $fB_p$, possible by reflexivity. For every $q\in P_0$ we have
\begin{equation}\label{eq:response}
 \begin{aligned}
 f(R_{q,p}v)
 &\ge fB_p(A_q v)-\eta
 \ge (1-r)\|fB_p\|-\eta\\
 &\ge (1-r)/(1+r)-\eta=:\kappa>0 .
 \end{aligned}
\end{equation}
The last step uses $1=\|fB_pA_p\|\le(1+r)\|fB_p\|$. By \eqref{eq:sum}, at least one summand has $|f(g_jv)|\ge\kappa/(mL)$.

For an arbitrary $q\in U$, take $q_i\in P_0$ tending to $q$. By Effros's theorem take $u_i\to I$ strongly with $u_i q=q_i$. Choose $g_i$ sending $q_i$ to $p$ with the last scalar bound. Then $g_i u_i q=p$ and
\[
             |f(g_i u_i v)|\ge\kappa/(mL)-N(u_i v-v).
\]
Thus (R) holds at $p$ with $c=\kappa/(2mL)$ on a ball contained in $U$. Transitivity gives it everywhere with the same constants. The correction on the right uses only strong convergence on the already selected vector $v$.

It remains to check (N) for $Y=X^{\uf}$ and $\Lambda=G^{\uf}$. In $S_Y$ take an open ball centred at the constant copy of $p$ of radius half that of the preceding ball. Every point in it has a unit representative in $P_0$ at every index. Indeed, on a set in $\uf$ the original unit representatives lie in $U$, where we approximate them to within $1/n$ by members of $P_0$. Elsewhere use $p$. For two points $a=[a_n]$ and $b=[b_n]$ in this ball use \eqref{eq:sum} with target $a_n$ and source $b_n$. Let $A=[A_{a_n}]$ and $B=[A_{b_n}]$. We obtain
\begin{equation}\label{eq:ultrasum}
 \begin{gathered}
 \|I-A\|,\|I-B\|\le r,\qquad
 R=\sum_{j=1}^m \alpha_j h_j,\qquad
 h_j\in\Lambda,\quad h_j b=a,\\
                        \|R-A^{-1}B\|\le\eta .
 \end{gathered}
\end{equation}
The common length and bounded coefficients allow us to take a separate scalar ultralimit for each coefficient. The inverses of $A_{a_n}$ are uniformly bounded. The construction uses only the chosen representatives.

Suppose $V_a\subseteq V_b$ for a family as in (N). Then $R V_b\subseteq V_a\subseteq V_b$. For every $t\ge0$,
\begin{equation}\label{eq:path}
 \|A(R+tI)-(1+t)I\|
       \le (1+r)\eta+(1+t)r<1+t .
\end{equation}
Indeed, subtract $B+tA$ and use \eqref{eq:eta}. Hence $R+tI$ is invertible. For $t>\|R\|$ its inverse preserves $V_b$ by the Neumann series. The set of $t\ge0$ with this property is closed by norm continuity of the inverse and closedness of $V_b$. It is open in the half-line by expanding the inverse near such a $t$ in powers of $(R+tI)^{-1}$. Thus it includes zero. We get $V_b=R V_b\subseteq V_a$. This establishes (N) on the ball and hence on the sphere.

Theorem~\ref{th:rigid} forces $D(X)=1$. Together with Proposition~\ref{prop:rough} this proves that if $N$ is not Hilbertian, the exceptional set $\{g:\dist(g,\M_e)<1\}$ is meagre. Since $\dist(g,\M_e)\le\|g\|=1$, the proof is complete.
\end{proof}

\section{Separability and equivalent formulations}\label{sec:quotient}
\subsection{Recovering an isometry from three differences}
The following operator lemma is independent of transitivity. For a norm $N$ and an equivalent Hilbert norm write $K\ge1$ for a constant comparing the two operator norms in both directions. As before $\dagger$ denotes the Hilbert space adjoint.

\begin{lem}\label{lem:recovery}
Let $\M\subseteq\End(X)$ be a norm-closed unital real subalgebra closed under $\dagger$. For every $\eps>0$ there is $\delta>0$, depending only on $K$ and $\eps$, with the following property. For $g,u\in\Iso(X)$ put $D_0=u-I$. If the distances of
\begin{equation}\label{eq:three}
                 A=gD_0,\qquad B=D_0g,\qquad C=gD_0^2
\end{equation}
from $\M$ are all less than $\delta$, then $\dist(u,\M)<\eps$. All distances are taken in the original operator norm.
\end{lem}
\begin{proof}
Set $T=AB=gD_0^2g$, so $C=Tg^{-1}$. If $T$ were invertible we would have $BT^{-1}C=D_0$. To handle a kernel or a nonclosed range, use the Tikhonov regularization \cite{EHN} with $\tau>0$,
\[
 S_\tau(T)=(T^\dagger T+\tau^2 I)^{-1}T^\dagger,\qquad
 P=I-S_\tau(T)T=\tau^2(T^\dagger T+\tau^2I)^{-1}.
\]
In the auxiliary Hilbert norm, $\|P\|_H\le1$ and $\|TP\|_H\le\tau/2$. For the latter, use $4\tau^2 T^\dagger T\le(T^\dagger T+\tau^2 I)^2$, which follows by squaring $T^\dagger T-\tau^2 I$, and multiply on both sides by the inverse of $T^\dagger T+\tau^2 I$. With $Y_0=gPg^{-1}$ the original norm satisfies
\begin{equation}\label{eq:residual}
 \begin{gathered}
 \|Y_0\|\le K,\qquad
 \|D_0^2Y_0\|=\|g^{-1}TPg^{-1}\|\le K\tau/2,\\
                 D_0-BS_\tau(T)C=D_0Y_0 .
 \end{gathered}
\end{equation}
For an integer $k\ge1$, summing the differences $u^{j+1}-u^j$ twice gives
\[
          u^k-I=kD_0+\sum_{j=0}^{k-2}(k-1-j)u^jD_0^2 .
\]
The sum is empty for $k=1$. Multiply on the right by $Y_0$ and use $\|u^j\|=1$. Then
\begin{equation}\label{eq:power}
 \|D_0Y_0\|\le 2K/k+(k-1)K\tau/4 .
\end{equation}
First choose $k$ large, then $\tau$ small to make the right side less than $\eps/2$, uniformly in $g,u$.

For this fixed $\tau$, the map $(A,B,C)\mapsto BS_\tau(AB)C$ is uniformly continuous on every bounded ball of triples, with a modulus depending only on the radius, $K$ and $\tau$. Products and adjoints have this property. For the inverse use $U^{-1}-V^{-1}=U^{-1}(V-U)V^{-1}$ and the common Hilbert norm bound $\tau^{-2}$ for the two inverses. Moreover, triples in $\M$ give outputs in $\M$. For $U=T^\dagger T+\tau^2 I$ and $s>\|U\|_H$, the estimate $\|I-U/s\|_H\le1-\tau^2/s$ gives $U^{-1}\in\M$ by a Neumann series whenever $T\in\M$.

The three norms in \eqref{eq:three} are at most $2,2,4$. Choose $\delta<1$ so that replacing the inputs by elements of $\M$ within $\delta$ changes the output by less than $\eps/2$. Combining this with \eqref{eq:residual} and \eqref{eq:power} and adding $I\in\M$ proves the lemma.
\end{proof}

If $g,gu,ug,gu^2$ all lie within $\alpha$ of the same translate $T_0+\M$, then
\[
              A=gu-g,\qquad B=ug-g,\qquad C=gu^2-2gu+g
\]
are within $2\alpha,2\alpha,4\alpha$ of $\M$, respectively. The centre has disappeared and Lemma~\ref{lem:recovery} applies whenever $4\alpha\le\delta$.

\subsection{Category and quotient balls}
For $T\in\End(X)$ and $a>0$, set
\[
 \begin{aligned}
 U(T,a)&=\{g\in G:\|Q_e(g-T)\|<a\},\\
 R(a)&=\{(g,h)\in G^2:\|Q_e(g-h)\|<a\}.
 \end{aligned}
\]
The following point matters because the quotient norm need not be continuous in the strong operator topology.

\begin{lem}\label{lem:category}
Each of $U(T,a)$ and $R(a)$, if nonmeagre, is comeagre on a nonempty open set in its ambient space.
\end{lem}
\begin{proof}
We verify that the two sets are analytic and use the Baire property of analytic sets \cite{Kechris}. Let $(x_j)$ be dense in $B_X$. An operator $C$ in a fixed closed operator ball is compact exactly when there are positive integers $s_l$ such that
\[
               \min_{1\le i\le s_l}N(Cx_j-Cx_i)\le 1/l
                          \qquad(j,l\ge1).
\]
Indeed this says precisely that the image of the dense sequence is totally bounded. With the integers included as a parameter in $\N^\N$, these are closed constraints in the strong topology on the ball.

Write $Z=g-T$ or $Z=g-h$. The condition $\|Q_e Z\|<a$ is equivalent to the existence of an integer $m\ge1$, real $c_i$, $k_i\in K_e$, a compact $C$, and a rational $0<r<a$ such that
\[
           N\left(\left(Z-\sum_{i=1}^{m} c_i k_i-C\right)x_j\right)\le r
                                  \qquad(j\ge1).
\]
The strict margin allows a finite sum by \eqref{eq:algebra}. Fix $m,r$ and an integer bound on the norm of $C$. All conditions on the tuple of parameters are closed in a Polish product, since $K_e$ is closed in $G$ and the operator ball is Polish. Projecting and taking the countable union gives analytic sets. A nonmeagre set with the Baire property agrees with a nonempty open set modulo a meagre set, proving the lemma.
\end{proof}

\begin{prop}\label{prop:balls}
If $N$ is not Hilbertian there is $\alpha>0$ such that $U(T,\alpha)$ is meagre for every $T\in\End(X)$, and $R(\alpha)$ is meagre in $G^2$.
\end{prop}
\begin{proof}
If a quadratic upper bound fails in $X$ or $X^*$, use $\alpha=1/2$. Were $U(T,\alpha)$ nonmeagre, it would be comeagre on a nonempty open set by Lemma~\ref{lem:category}. Its square would meet the comeagre set in Proposition~\ref{prop:rough} with $b=2$. For the resulting pair the triangle inequality gives $\|Q_e(g-h)\|<1$, contrary to \eqref{eq:tuple}.

When both upper bounds hold, use the auxiliary inner product from Section~\ref{sec:operators}. The algebra $\M_e$ is closed under the corresponding adjoint. Take $\delta$ from Lemma~\ref{lem:recovery} with $\eps=1/2$ and $\alpha=\delta/4$. Suppose $U(T,\alpha)$ is comeagre in a nonempty open set $O$. By continuity of multiplication there are a nonempty open $V\subset O$ and a neighbourhood $W$ of $I$ such that for every $g\in V$ and $u\in W$ we have
\[
                         g,\ gu,\ ug,\ gu^2\in O .
\]
Fix $u\in W$. As functions of $g$ each of the four maps is a homeomorphism onto an open subset of $O$. The four requirements that the images lie in $U(T,\alpha)$ are therefore comeagre in $V$ and hold simultaneously for some $g$. Lemma~\ref{lem:recovery} and the observation following it give $\dist(u,\M_e)<1/2$. This holds on all of $W$, contradicting Theorem~\ref{th:distance}. Lemma~\ref{lem:category} now shows that every $U(T,\alpha)$ is meagre.

Finally, if $R(\alpha)$ were nonmeagre it would be comeagre on an open rectangle $V_1\times V_2$. Take countably many open dense subsets of the rectangle whose intersection lies in $R(\alpha)$. For each of these sets and each nonempty member $B$ of a countable base of $V_2$, intersect with $V_1\times B$ and project to $V_1$. These projections are open dense. Any $g$ in their common intersection has a comeagre section of $R(\alpha)$ in $V_2$, contradicting meagreness of $U(g,\alpha)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:C}]
Theorem~\ref{th:distance} proves the equivalence of (i)--(iii), and (ii) implies (iv) by taking $E=G$. If (i) fails and $Q_e(E)$ is norm separable, cover it by countably many open balls of radius $\alpha$ with centres $Q_e(T_j)$. By Proposition~\ref{prop:balls} their inverse images in $G$ are all meagre, so $E$ is meagre. This proves the equivalence.

For the last assertion we give the Cantor construction of Mycielski type \cite{Mycielski}. In the non-Hilbertian case $G$ has no isolated points, since the orbit map is open onto a sphere without isolated points. Choose a compatible complete metric on $G$ and open dense sets $O_n\subseteq G^2$ whose intersection misses $R(\alpha)$. Start in a given nonempty open patch. At level $n$ choose two distinct points in each preceding patch so that every ordered pair of distinct chosen points belongs to $\bigcap_{j\le n}O_j$. This is possible in the finite product of the patches because each projection onto two distinct coordinates is open and the diagonals are nowhere dense. Surround the points by open sets of diameter less than $2^{-n}$ with pairwise disjoint closures inside their parent patches and with products of different closures still contained in the indicated finite intersection. Each infinite branch yields a unique point. The resulting continuous injection of $\{0,1\}^{\N}$ into $G$ has compact domain and its image has the required separation in quotient norm.
\end{proof}

\begin{cor}\label{cor:separable}
In the non-Hilbertian case, for every fixed operator-norm separable subspace $\mathcal R\subseteq\End(X)$ we have
\[
           \dist(g,\M_e+\mathcal R)\ge\alpha
\]
on a comeagre set, with the same $\alpha$ as in Proposition~\ref{prop:balls}.
\end{cor}
\begin{proof}
Take a countable dense subset of $\mathcal R$ and discard the union of the sets $U(T,\alpha)$ over its members. Use continuity of the distance in the centre for the operator norm.
\end{proof}

\subsection{The remaining question}
Let $X$ be separable and transitive. Can one find a nonmeagre $E\subset G$ and bounded operators $T_1,T_2,\ldots$ such that
\[
              \inf_{j\ge1}\dist(g-T_j,\M_e)=0\qquad(g\in E)?
\]
This is exactly Theorem~\ref{th:C}(iv) expressed in terms of approximants. A positive answer for every such $X$ would settle the real separable rotation problem. Strong separability of $G$ gives approximation on finitely many vectors. The condition above asks for approximation uniform on the unit ball after allowing the specified corrections.

\section*{Use of AI}
The author selected the research direction and requested verification of the results. OpenAI Codex contributed substantially to the construction of the proofs, literature searches, writing, translation and review, and produced and tested the Lean code.

\section*{Formal verification}
The accompanying Lean~4 files establish Theorems~\ref{th:A} and~\ref{th:B}. For Theorem~\ref{th:A} they follow the direct proof using compactness of pairs. For Theorem~\ref{th:B} they use the positive scalar bound \eqref{eq:positive}, the quadratic penalty and dyadic scales. Both proofs use discrete summation in place of the integral estimate \eqref{eq:integral}. The files also establish the rigidity implication in Theorem~\ref{th:rigid} for the contact spaces \eqref{eq:contactfield}, the derivative identity \eqref{eq:exchange} and the absolute scalar criterion of Theorem~\ref{th:scalar} with a positive margin in the approximating inequalities. For Theorem~\ref{th:C} the checks cover the rank-one correction and the construction of an invariant inner product from local motion and quadratic bounds. They do not cover the full operator approximation argument.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{.32em}
\bibitem{Ader}
O.~B. Ader,
\emph{An affine invariant of convex regions},
Duke Math. J. \textbf{4} (1938), 291--299.

\bibitem{Banach}
S. Banach,
\emph{Th\'eorie des op\'erations lin\'eaires},
Monografje Matematyczne, vol.~1, Warsaw, 1932.

\bibitem{Bollobas}
B. Bollob\'as,
\href{https://doi.org/10.1112/blms/2.2.181}{\emph{An extension to the theorem of Bishop and Phelps}},
Bull. London Math. Soc. \textbf{2} (1970), 181--182.

\bibitem{Bor}
S. Borzdy\'nski,
\href{https://hexagonmath.org/2612.07520v1}{\emph{Contractive projections of finite codimension in almost transitive Banach spaces}},
Hexagon 2612.07520v1 (2026).

\bibitem{Wheel}
F. Cabello S\'anchez,
\href{https://arxiv.org/abs/2109.01906}{\emph{Wheeling around Mazur rotations problem}},
arXiv:2109.01906 (2021).

\bibitem{CFR}
F. Cabello S\'anchez, V. Ferenczi and B. Randrianantoanina,
\href{https://doi.org/10.1007/s40863-021-00234-3}{\emph{On Mazur rotations problem and its multidimensional versions}},
S\~ao Paulo J. Math. Sci. \textbf{16} (2022), 406--458.
\href{https://arxiv.org/abs/2012.08344v2}{arXiv:2012.08344v2}.

\bibitem{Effros}
E.~G. Effros,
\href{https://doi.org/10.2307/1970381}{\emph{Transformation groups and $C^*$-algebras}},
Ann. of Math. (2) \textbf{81} (1965), 38--55.

\bibitem{Ekeland}
I. Ekeland,
\href{https://doi.org/10.1016/0022-247X(74)90025-0}{\emph{On the variational principle}},
J. Math. Anal. Appl. \textbf{47} (1974), 324--353.

\bibitem{EHN}
H.~W. Engl, M. Hanke and A. Neubauer,
\emph{Regularization of Inverse Problems},
Kluwer, Dordrecht, 1996.

\bibitem{GK}
F. Grundbacher and T. Kobos,
\href{https://doi.org/10.1112/mtk.70062}{\emph{On certain extremal Banach--Mazur distances and Ader's characterization of distance ellipsoids}},
Mathematika \textbf{72} (2026), e70062.
\href{https://arxiv.org/abs/2407.08829}{arXiv:2407.08829}.

\bibitem{Hamad}
S. Hamad,
\href{https://hexagonmath.org/2612.08115v1}{\emph{Contractive automorphisms, Hessian bounds and semitransitive renormings of $L_p$}},
Hexagon 2612.08115v1 (2026).

\bibitem{Heinrich}
S. Heinrich,
\href{https://doi.org/10.1515/crll.1980.313.72}{\emph{Ultraproducts in Banach space theory}},
J. Reine Angew. Math. \textbf{313} (1980), 72--104.

\bibitem{Hughes}
T.~B. Hughes,
\href{https://hexagonmath.org/2612.00618v1}{\emph{Microtransitive Banach spaces are Hilbert spaces}},
Hexagon 2612.00618v1 (2026).

\bibitem{IM}
T. Ibarluc\'ia and M. Megrelishvili,
\href{https://doi.org/10.1016/j.aim.2021.107599}{\emph{Maximal equivariant compactification of the Urysohn spaces and other metric structures}},
Adv. Math. \textbf{380} (2021), 107599.

\bibitem{Kechris}
A.~S. Kechris,
\href{https://doi.org/10.1007/978-1-4612-4190-4}{\emph{Classical Descriptive Set Theory}},
Graduate Texts in Mathematics, vol.~156, Springer, New York, 1995.

\bibitem{Kwapien}
S. Kwapie\'n,
\href{https://doi.org/10.4064/sm-44-6-583-595}{\emph{Isomorphic characterizations of inner product spaces by orthogonal series with vector valued coefficients}},
Studia Math. \textbf{44} (1972), 583--595.

\bibitem{Mycielski}
J. Mycielski,
\href{https://doi.org/10.4064/fm-55-2-139-147}{\emph{Independent sets in topological algebras}},
Fund. Math. \textbf{55} (1964), 139--147.

\bibitem{Preiss}
D. Preiss,
\href{https://doi.org/10.1016/0022-1236(90)90147-D}{\emph{Differentiability of Lipschitz functions on Banach spaces}},
J. Funct. Anal. \textbf{91} (1990), 312--345.

\bibitem{Tanaka}
T. Tanaka,
\href{https://hexagonmath.org/2612.06067v1}{\emph{Convex-transitive norms with a nontrivial finite-rank isometry are Hilbertian: Resolution of Cabello S\'anchez's problem}},
Hexagon 2612.06067v1 (2026).

\bibitem{Tca}
A. Tcaciuc,
\href{https://hexagonmath.org/2612.07677v1}{\emph{Compact perturbations of the identity on almost transitive Banach spaces}},
Hexagon 2612.07677v1 (2026).

\bibitem{XiangM}
Z. Xiang,
\href{https://hexagonmath.org/2612.05910v1}{\emph{Almost transitive norms with Kalton's property (M)}},
Hexagon 2612.05910v1 (2026).

\bibitem{XiangS}
Z. Xiang,
\href{https://hexagonmath.org/2612.06515v1}{\emph{Contractions on stable almost transitive Banach spaces}},
Hexagon 2612.06515v1 (2026).

\bibitem{XiangO}
Z. Xiang,
\href{https://hexagonmath.org/2612.07020v1}{\emph{Almost transitive subspaces of Schatten classes and scattered $C^*$-algebras}},
Hexagon 2612.07020v1 (2026).
\end{thebibliography}
\endgroup
\end{document}